\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=6.8in,textheight=9in,headsep=0.50in,centering]{geometry}
\renewcommand{\baselinestretch}{1.20}
\usepackage{microtype,enumitem,xcolor,hyperref,bookmark}

\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\PV}{PV}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\sgn}{sgn}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}{Corollary}[section]
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}
\allowdisplaybreaks[1]
\theoremstyle{definition}
\newtheorem{remark}{Remark}[section]
\makeatletter
\@ifundefined{subjclassname@2020}{%
 \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}%
}{}
\makeatother

\hypersetup{
 pdftitle={Existence and shape of cylindrically symmetric traveling fronts for the balanced fractional Allen–Cahn equation},
 pdfauthor={Changfeng Gui, Mingfeng Zhao},
 pdfsubject={Balanced fractional traveling waves and interface asymptotics},
 pdfkeywords={fractional Allen-Cahn equation, cylindrical symmetry, traveling fronts, balanced potentials, interface asymptotics}}
\title[Cylindrically symmetric fractional traveling fronts]{Cylindrically symmetric traveling fronts for the balanced fractional Allen--Cahn equation}
\author[C. Gui]{Changfeng Gui}
\address{Department of Mathematics, University of Macau, Taipa,
	Macau SAR 519000, China.}
\email{changfenggui@um.edu.mo}

\author[M. Zhao]{Mingfeng Zhao}
\address{School of Mathematics, Southwestern University of Finance
	and Economics, Chengdu 611130, China.}
\email{mingfengzhao@swufe.edu.cn}
\date{}

\begin{document}
\makeatletter
{\small\check@mathfonts}
\makeatother
\begin{abstract}
We consider the fractional Allen--Cahn equation $u_t=-(-\Delta)^su-F'(u)$
in $\R^n\times\R$, where $F$ has two nondegenerate global minima at
$\pm1$ and may have other local minima. Although planar fronts joining
the two wells are stationary, we construct a cylindrically symmetric
traveling front $U(r,z-ct)$ for every $n\geq1$, $0<s<1$ and prescribed
speed $c>0$. With $r=|x|$, the profile satisfies
\begin{align*}
    U_z>0,\qquad U_r<0\quad(r>0),\qquad
    U(r,\pm\infty)=\pm1,\qquad U(\infty,z)=-1 .
\end{align*}
For each such front, $H_\theta$ is defined by $U(r,H_\theta(r))=\theta$,
$\theta\in(-1,1)$. If $n\geq2$, we prove that
\begin{align*}
    H_\theta(r)\sim A_{n,s,c,F}
    \begin{cases}
        r^2, & 1/2<s<1,\\
        r^2/\log r, & s=1/2,\\
        r^{1+2s}, & 0<s<1/2
    \end{cases}
    \qquad\textnormal{as }r\to\infty .
\end{align*}
In the plane ($n=1$), we have $H_\theta(r)\sim A_{1,s,c,F}r^{1+2s}$ for all $0<s<1$,
with no logarithmic correction at $s=1/2$. Moreover we compute $A_{n,s,c,F}$ explicitly
in each case. 
\end{abstract}
\maketitle

\section{Introduction}\label{sec:1}

We consider the following fractional Allen--Cahn equation
\begin{align}\label{eqn:1-1}
    u_t=-(-\Delta_{\R^{n+1}})^su-f(u),
    \qquad (x,z)\in\R^n\times\R,\quad n\geq1,
\end{align}
where $0<s<1$ and the potential $F$ satisfies
\begin{equation*}\tag{A}\label{asm:1-1}
    \begin{gathered}
    f=F'\in C^2(\R),\qquad F(-1)=F(1)=0,\qquad
    F(t)>0\quad(t\ne-1,1),\\
    f'(-1)>0,\qquad f'(1)>0.
    \end{gathered}
\end{equation*}
Condition \eqref{asm:1-1} allows other local minima of $F$ in $(-1,1)$.
The operator $(-\Delta)^s$ acts on all the variables $(x,z)$. Its Fourier
symbol is $(|\xi|^2+\eta^2)^s$, where $(\xi,\eta)$ are the variables
dual to $(x,z)$.

We seek solutions of \eqref{eqn:1-1} of the form
$u(x,z,t)=U(x,z-ct)$ with $c>0$. Since $u_t=-cU_z$, the profile
$U$ satisfies
\begin{align}\label{eqn:1-2}
    L_{n+1,s}U-cU_z+f(U)=0\quad\textnormal{in }\R^{n+1},
    \qquad L_{d,s}=(-\Delta_{\R^d})^s.
\end{align}
Under assumption \eqref{asm:1-1}, an increasing front joining $-1$ to
$1$ cannot travel with positive speed if it depends only on $z$
(see \textbf{Lemma~\ref{lem:2-2}}(ii)). Can a cylindrically symmetric
front travel with any prescribed speed $c>0$? If so, how fast does
the height of each level surface grow as $r=|x|\to\infty$?

For the classical Allen--Cahn equation, Hamel, Monneau and
Roquejoffre~\cite{HMR} constructed fronts with conical level surfaces
when the wells have unequal depths. Under assumption \eqref{asm:1-1},
Chen, Guo, Hamel, Ninomiya and Roquejoffre~\cite[Theorems~1 and~2]{CGHNR}
proved the existence of cylindrically symmetric fronts for every $c>0$
and determined the asymptotic behavior of their level surfaces.
In $\R^2$, Gui~\cite{Gui2012} proved that a monotone front joining
the two wells is even in the transverse variable after a translation.
Taniguchi~\cite{Taniguchi2020} obtained axisymmetric fronts by letting
the difference between the well depths tend to zero in a family of
pyramidal fronts. For $n\geq2$, he also constructed fronts with
prescribed ratios between the transverse intercepts of one level at
a fixed height~\cite[Theorem~1]{Taniguchi2019}.

For the fractional Allen--Cahn equation, we studied the speed of
one-dimensional traveling waves in~\cite{GuiZhao}. Ma, Niu and
Wang~\cite{MNW2019,MNW2022} studied their stability and constructed
V-shaped fronts in $\R^2$. For $1/2<s<1$, Chan and
Wei~\cite[Theorem~1.2]{ChanWei} constructed pyramidal fronts in
$\R^3$. In the same dimension and range of $s$, Ma and
Wang~\cite[Theorem~1.1]{MaWang2021} obtained a cylindrically symmetric
front for $v_t+L_{3,s}v=g(v)$. Their hypothesis (H) requires that
$g$ have exactly three zeros $0,a,1$ with $0<a<1$ and that
$\int_0^1g(v)\dd v>0$. If $k>0$ is the planar wave speed, their
result holds for every axial speed $c>k$.

To compare the two equations when $n=2$, let's define
$v(x,z,t)=(1-u(x,-z,t))/2$. By \eqref{eqn:1-1} and \eqref{asm:1-1},
we have $v_t+L_{3,s}v=g(v)$, where
\begin{align*}
    g(v)=\frac12 f(1-2v),\qquad
    \int_0^1g(v)\dd v=\frac14\int_{-1}^1 f(t)\dd t
    =\frac{F(1)-F(-1)}4=0 .
\end{align*}
Hence Ma and Wang's theorem does not cover the balanced case, even
in $\R^3$ for $1/2<s<1$. In~\cite[Eq.~(3.7)]{MaWang2021}, the number of faces
of the pyramid tends to infinity with $g$, $k$ and $c$ fixed.
For fixed $c>0$, the slope $m_*=\sqrt{c^2-k^2}/k$ of each face
tends to infinity as $k\downarrow0$.

In \textbf{Theorem~\ref{thm:1-1}} we extend the existence result
of~\cite[Theorem~1]{CGHNR} to every $0<s<1$. We keep the balanced
potential $F$ and the speed $c$ fixed throughout the construction.
To the best of our knowledge, both the existence of these fronts
and the precise asymptotic formulas for their level surfaces are new
for the balanced fractional Allen--Cahn equation.

\begin{theorem}\label{thm:1-1}
Assume that $F$ satisfies \eqref{asm:1-1}. Then for any $n\geq1$,
$0<s<1$ and $c>0$, there exists a bounded classical solution $U$ of
equation \eqref{eqn:1-2} with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.1em]
\item For $r=|x|$, we have
\begin{align}\label{eqn:1-3}
    -1<U<1,\qquad U(x,z)=U(r,z),\qquad
    U_z>0,\qquad U_r<0\quad(r>0).
\end{align}
\item The solution $U$ has the following limits at infinity.
\begin{align}\label{eqn:1-4}
    \lim_{z\longrightarrow-\infty}U(x,z)=-1,\qquad
    \lim_{z\longrightarrow+\infty}U(x,z)=1,\qquad
    \lim_{r\longrightarrow\infty}U(r,z)=-1.
\end{align}
The first two limits are locally uniform in $x$, and the last one is
locally uniform in $z$.
\item For any $\theta\in(-1,1)$, the level surface $U=\theta$ is
the graph of a $C^2$ function $z=H_\theta(r)$. Moreover,
$H_\theta'(r)>0$ for all $r>0$ and $H_\theta(r)\to\infty$ as
$r\to\infty$.
\end{enumerate}
\end{theorem}

The growth of the level surfaces also depends on the balance of the wells.
For the profile $W$ of Ma and Wang~\cite[Eq.~(3.14)]{MaWang2021},
we have $W_z>0$ and $W(0,z)\leq W(r,z)\leq W(0,z+m_*r)$. Hence
\begin{align*}
    W(r,h_\lambda(r))=\lambda\in(0,1)
    \quad\Longrightarrow\quad
    0\leq h_\lambda(0)-h_\lambda(r)\leq m_*r .
\end{align*}
For the fronts in \textbf{Theorem~\ref{thm:1-1}}, we have $H_\theta(r)/r\to\infty$.
In \textbf{Theorems~\ref{thm:1-2}--\ref{thm:1-5}} we determine
the leading term of $H_\theta$ for every front satisfying
\eqref{eqn:1-3} and \eqref{eqn:1-4} with the stated local uniformity. For fixed $n,s,c$ and $F$, the leading coefficient
is independent of both the front and the level $\theta$.

The coefficients involve the increasing solution $q$ of
\begin{align*}
    L_{1,s}q+f(q)=0\quad\textnormal{in }\R,\qquad q(\pm\infty)=\pm1.
\end{align*}
For $s=1/2$, Cabr\'e and Sol\`a-Morales~\cite{CabreSola}
characterized the existence of such layers in terms of the two absolute
minima of the boundary potential. Palatucci, Savin and Valdinoci
\cite{PSV} obtained the increasing layer by minimizing the fractional
energy and estimated the decay of its derivative. For $0<s<1$,
Cabr\'e and Sire~\cite{CSireI,CSireII} proved that $q$ exists
and is unique up to translation (see~\cite[Theorem~2.4]{CSireII}).
We recall their estimates for $q$ and $q'$ in \textbf{Lemma~\ref{lem:2-1}}.

For any $0<s<1$, let's define
\begin{align}\label{eqn:1-5}
    m_s=\int_\R(q')^2\dd t,\qquad
    \kappa_s=\frac{2\Gamma(s+1/2)}{\sqrt\pi\Gamma(1-s)}.
\end{align}
When $n\geq2$ and $0<s<1/2$, the constant $\kappa_{n,s}$ is defined by
\begin{align}\label{eqn:1-6}
    \kappa_{n,s}=\frac{2\Gamma(n/2+s)\Gamma(1/2-s)}
    {\sqrt\pi\Gamma(1-s)\Gamma(n/2-s)}.
\end{align}
When $1/2<s<1$, the energy of $q$ is defined by
\begin{equation}\label{eqn:1-7}
    \begin{split}
    \sigma_s&=\frac{C_{1,s}}4\iint_{\R^2}
    \frac{(q(t)-q(t'))^2}{|t-t'|^{1+2s}}\dd t\dd t'
    +\int_\R F(q(t))\dd t,
    \qquad C_{1,s}=\frac{4^s\Gamma(1/2+s)}{\sqrt\pi|\Gamma(-s)|}.
    \end{split}
\end{equation}
These constants are positive and finite in their respective ranges.
Moreover, $m_s$ and $\sigma_s$ are independent of the choice of the
translate of $q$.

For any $\theta\in(-1,1)$ and $z>H_\theta(0)$, let's define
$R_\theta(z)$ by $U(R_\theta(z),z)=\theta$. Since $H_\theta'(r)>0$
for all $r>0$, we have $R_\theta=(H_\theta|_{(0,\infty)})^{-1}$.

For $n\geq2$, the height $H_\theta^{\rm loc}$ of the classical front
satisfies $H_\theta^{\rm loc}(r)/r^2\to c/[2(n-1)]$
by~\cite[Theorem~2]{CGHNR}. For $1/2<s<1$,
\textbf{Theorem~\ref{thm:1-2}} shows that the growth is still
quadratic and that the classical coefficient is multiplied by
$m_s/\sigma_s$.

\begin{theorem}\label{thm:1-2}
Assume that $n\geq2$, $1/2<s<1$ and $c>0$. If $F$ satisfies
\eqref{asm:1-1} and $U$ is a bounded classical solution of equation
\eqref{eqn:1-2} satisfying \eqref{eqn:1-3} and \eqref{eqn:1-4}
with the local uniformity stated in \textbf{Theorem~\ref{thm:1-1}}, then we have
\begin{align}\label{eqn:1-8}
    \lim_{r\longrightarrow\infty}\frac{H_\theta(r)}{r^2}
    =\frac{cm_s}{2(n-1)\sigma_s}
    \qquad\textnormal{for every fixed }\theta\in(-1,1).
\end{align}
Equivalently, for any fixed $\theta\in(-1,1)$, we have
\begin{align}\label{eqn:1-9}
    \lim_{z\longrightarrow\infty}\frac{R_\theta(z)^2}{z}
    =\frac{2(n-1)\sigma_s}{cm_s}.
\end{align}
\end{theorem}

At $s=1/2$, the interaction between the two ends of $q$ in
\eqref{eqn:1-7} diverges logarithmically. Indeed, with $t'=-u$,
we have $q(t)-q(-u)\to2$ as $\min\{t,u\}\to\infty$ and
\begin{align*}
    \int_1^R\int_1^R\frac{\dd u\dd t}{(t+u)^2}
    =\log\frac{(R+1)^2}{4R}.
\end{align*}
In \textbf{Theorem~\ref{thm:1-3}} we show that the height grows
like $r^2/\log r$ and determine the exact coefficient.

\begin{theorem}\label{thm:1-3}
Assume that $n\geq2$, $s=1/2$ and $c>0$. If $F$ satisfies
\eqref{asm:1-1} and $U$ is a bounded classical solution of equation
\eqref{eqn:1-2} satisfying \eqref{eqn:1-3} and \eqref{eqn:1-4}
with the local uniformity stated in \textbf{Theorem~\ref{thm:1-1}}, then we have
\begin{align}\label{eqn:1-10}
    \lim_{r\longrightarrow\infty}\frac{H_\theta(r)\log r}{r^2}
    =\frac{\pi c m_{1/2}}{4(n-1)}
    \qquad\textnormal{for every fixed }\theta\in(-1,1).
\end{align}
\end{theorem}

For $0<s<1/2$, the fractional mean curvature of a ball of radius $R$
is proportional to $R^{-2s}$. In \textbf{Theorem~\ref{thm:1-4}} we
relate the coefficient of $r^{1+2s}$ to the fractional mean curvature
of the unit ball through $\kappa_{n,s}$ (see \textbf{Section~\ref{sec:6}}).

\begin{theorem}\label{thm:1-4}
Assume that $n\geq2$, $0<s<1/2$ and $c>0$. If $F$ satisfies
\eqref{asm:1-1} and $U$ is a bounded classical solution of equation
\eqref{eqn:1-2} satisfying \eqref{eqn:1-3} and \eqref{eqn:1-4}
with the local uniformity stated in \textbf{Theorem~\ref{thm:1-1}}, then we have
\begin{align}\label{eqn:1-11}
    \lim_{r\longrightarrow\infty}\frac{H_\theta(r)}{r^{1+2s}}
    =\frac{cm_s}{(1+2s)\kappa_{n,s}}
    \qquad\textnormal{for every fixed }\theta\in(-1,1).
\end{align}
Equivalently, for any fixed $\theta\in(-1,1)$, we have
\begin{align*}
    \lim_{z\longrightarrow\infty}\frac{R_\theta(z)^{1+2s}}{z}
    =\frac{(1+2s)\kappa_{n,s}}{cm_s}.
\end{align*}
\end{theorem}

For $n=1$, Chen et al.~\cite[Theorem~2 and Eq.~(6.2)]{CGHNR}
proved that the height of the classical front satisfies
\begin{align*}
    \lim_{r\longrightarrow\infty}
    \frac{H_\theta^{\rm loc}(r)}{\cosh(2\sqrt{f'(1)}\,r)}=B_\theta,
\end{align*}
where $B_\theta>0$ depends on $\theta$.
By \textbf{Theorem~\ref{thm:1-5}}, the fractional front has algebraic
growth $r^{1+2s}$ with the same leading coefficient for all levels.
At $s=1/2$ the growth is quadratic, without the logarithmic factor
in \eqref{eqn:1-10}.

\begin{theorem}\label{thm:1-5}
Assume that $n=1$, $0<s<1$ and $c>0$. If $F$ satisfies
\eqref{asm:1-1} and $U$ is a bounded classical solution of equation
\eqref{eqn:1-2} satisfying \eqref{eqn:1-3} and \eqref{eqn:1-4}
with the local uniformity stated in \textbf{Theorem~\ref{thm:1-1}}, then we have
\begin{align}\label{eqn:1-12}
    \lim_{r\longrightarrow\infty}\frac{H_\theta(r)}{r^{1+2s}}
    =\frac{cm_s}{(1+2s)\kappa_s}
    =\frac{cm_s\sqrt\pi\Gamma(1-s)}
    {2(1+2s)\Gamma(s+1/2)}
    \qquad\bigl(\theta\in(-1,1)\bigr).
\end{align}
In particular, if $s=1/2$, then we have
\begin{align}\label{eqn:1-13}
    \lim_{r\longrightarrow\infty}\frac{H_\theta(r)}{r^2}
    =\frac{\pi c m_{1/2}}4.
\end{align}
Equivalently, for any fixed $\theta\in(-1,1)$, we have
\begin{align*}
    \lim_{z\longrightarrow\infty}\frac{R_\theta(z)^{1+2s}}{z}
    =\frac{(1+2s)\kappa_s}{cm_s}.
\end{align*}
\end{theorem}

We explain how the four limits follow from a single integral relation.
Let $\alpha$ be as in \eqref{eqn:2-7}, choose $q(0)=\alpha$ and
write $R=R_\alpha$. By \textbf{Lemma~\ref{lem:4-2}}, we have
\begin{align*}
    R(z)\to\infty,\qquad
    R_\theta(z)-R(z)\longrightarrow-q^{-1}(\theta)
    \quad\textnormal{as }z\to\infty .
\end{align*}
In particular, $R_\theta(z)/R(z)\to1$ for each fixed $\theta\in(-1,1)$.
For $Z$ sufficiently large, we prove the following relation, where
$A\sim B$ means that $A/B\to1$.
\begin{align}\label{eqn:1-14}
    cm_s R(z)\sim\int_Z^z\mathcal F_{n,s}(R(t))\dd t,\qquad
    \mathcal F_{n,s}(R)=
    \begin{cases}
    \kappa_s R^{-2s}, & n=1,\\
    (n-1)\sigma_s/R, & n\geq2,\ s>1/2,\\
    2(n-1)\log R/(\pi R), & n\geq2,\ s=1/2,\\
    \kappa_{n,s}R^{-2s}, & n\geq2,\ s<1/2 .
    \end{cases}
\end{align}

\begin{remark}\label{rem:1-1}
For $0<s<1/2$, the formula for $\kappa_{n,s}$ in \eqref{eqn:1-6}
reduces to $\kappa_s$ when $n=1$, since the factors
$\Gamma(1/2-s)$ cancel. For $1/2\leq s<1$, the terms in
\eqref{eqn:1-14} containing $n-1$ vanish when $n=1$, while
$\kappa_sR^{-2s}$ remains positive.
\end{remark}

The change at $s=1/2$ for $n\geq2$ also occurs in the stationary
problem.
Cabr\'e and Cinti~\cite{CabreCinti} obtained sharp energy bounds
for global minimizers. Savin and Valdinoci~\cite{SavinValdinoci}
proved that the rescaled energies $\Gamma$-converge to a multiple
of the classical perimeter for $s\geq1/2$ and of the fractional
perimeter for $s<1/2$.

Imbert and Souganidis~\cite{ImbertSouganidis} studied the motion of
interfaces for fractional reaction-diffusion equations. For a layer
constructed from the signed distance to a given smooth hypersurface,
Patrizi and Vaughan~\cite[Eq.~(1.8) and Theorem~1.3]{PatriziVaughan}
identified the curvature limits with the respective normalizations
$\eps$, $\eps|\log\eps|$ and $\eps^{2s}$ for $s>1/2$, $s=1/2$ and
$s<1/2$. For suitable initial data, Patrizi and
Vaughan~\cite[Theorem~1.1]{PVLoops} proved convergence to mean
curvature flow for $s=1/2$, and Hasani and
Patrizi~\cite[Theorem~1.1]{HasaniPatrizi} proved convergence to
fractional mean curvature flow for $0<s<1/2$.

In these evolution problems the width of the initial layers tends
to zero. With $\eps=1/R$, the three normalizations above agree with
the orders of $\mathcal F_{n,s}(R)$ in \eqref{eqn:1-14} for $n\geq2$.
In \textbf{Theorems~\ref{thm:1-2}--\ref{thm:1-4}}, we fix a traveling
wave and let $z\to\infty$. Both $R(z)$ and the profile near $r=R(z)$
are unknown. We derive \eqref{eqn:1-14} directly from \eqref{eqn:1-2}.
This integral relation suffices to determine the leading coefficient of
$H_\theta$ without assuming a pointwise asymptotic formula for $R'(z)$.

For $n=1$, the level $U(|x|,z)=\alpha$ consists of two points
$x=\pm R(z)$ at each sufficiently large height $z$. In a
one-dimensional evolution problem, Patrizi and Valdinoci
\cite[Eq.~(1.8) and Theorem~1.1]{PatriziValdinoci} derived an
attractive force proportional to $d^{-2s}$ between two oppositely
oriented layers at distance $d$. In our problem $d=2R(z)$, and
$L_{2,s}$ acts on both $x$ and $z$. We compute the contribution
$\kappa_sR^{-2s}$ of this interaction in \eqref{eqn:6-4} and obtain
the limit in \textbf{Theorem~\ref{thm:1-5}}.

In \textbf{Section~\ref{sec:3}}, we construct
solutions on expanding half-cylinders. By \textbf{Lemma~\ref{lem:2-2}},
we can exclude nonconstant stationary profiles approaching $-1$ at
infinity and one-dimensional fronts of positive speed ending at $1$.
These exclusions allow us to pass to the limit and prove
\textbf{Theorem~\ref{thm:1-1}}.

\begin{samepage}
Since $F$ may have other local minima, we must also exclude
constant limits of translates of $U$ in $(-1,1)$. Let $\alpha_-$
and $\alpha$ be as in \eqref{eqn:2-7}. By constructing a radial
comparison function from $q$, we find $L>0$ such that
\begin{align*}
    \min_{\overline B_L(P)}U>\alpha_-\quad\Longrightarrow\quad
    U(P)>\alpha .
\end{align*}
\end{samepage}
Every zero of $f$ in $(-1,1)$ belongs to $(\alpha_-,\alpha)$.
Hence no such zero can be a constant limit. In
\textbf{Section~\ref{sec:4}}, we use this fact and a comparison of
two directional derivatives to prove that
\begin{align*}
    U(R(z)+\xi,z+\tau)\longrightarrow q(-\xi)
    \quad\textnormal{locally in }C^2(\R^2),\qquad R'(z)\to0 .
\end{align*}

In \textbf{Section~\ref{sec:5}}, we multiply the equation for the
extension $V$ of $U$ by $V_r$ and integrate over $r>h$, where $h=0$
for $n=1$ and $h=R/2$ for $n\geq2$. Since $U_z>0$, the change of
variables $v=U(r,t)$ for fixed $r$ yields
\begin{align*}
    \int_Z^z U_z(r,t)(-U_r(r,t))\dd t
    =\int_{U(r,Z)}^{U(r,z)}-U_r(r,H_v(r))\dd v .
\end{align*}
By \textbf{Lemma~\ref{lem:4-2}}, for each $v\in(-1,1)$ we have
$-U_r(r,H_v(r))\to q'(q^{-1}(v))$ as $r\to\infty$.
This accounts for the factor $m_s$ in \eqref{eqn:1-14}, since
\begin{align*}
    \int_{-1}^1q'(q^{-1}(v))\dd v=\int_\R(q'(t))^2\dd t=m_s .
\end{align*}
In \textbf{Section~\ref{sec:6}}, we compute $\mathcal F_{n,s}$ and
complete the proofs of \textbf{Theorems~\ref{thm:1-2}--\ref{thm:1-5}}.
\textbf{Appendix~\ref{sec:A}} contains the proof of the interior estimates.

\section{Normalization and comparison principles}\label{sec:2}

In this section we establish the comparison results needed in the
proof of \textbf{Theorem~\ref{thm:1-1}}. We shall use the one-dimensional
solution $q$ both to rule out certain limiting solutions and to
construct a radial subsolution.

\subsection{The fractional Laplacian and dimension reduction}

Let $X$ be a point in $\R^d$. In equation \eqref{eqn:1-2} we have
$d=n+1$ and $X=(x,z)$. If the solution is independent of $z$, we
shall see that we may take $d=n$. For convenience, let's define
$\beta$ and $a$ by
\begin{align*}
    \beta=2s\in(0,2),\qquad a=1-\beta\in(-1,1).
\end{align*}
For any $d\geq1$, the fractional Laplacian is defined by
\begin{align}\label{eqn:2-1}
    L_{d,s}v(X)=C_{d,s}\PV\int_{\R^d}
    \frac{v(X)-v(Y)}{|X-Y|^{d+2s}}\dd Y,
    \qquad C_{d,s}=\frac{4^s\Gamma(d/2+s)}{\pi^{d/2}|\Gamma(-s)|}.
\end{align}
With this normalization (see~\cite[Eq.~(1.2) and Remark~3.11]{CSireI}),
we have $\widehat{L_{d,s}v}(\xi)=|\xi|^{2s}\widehat v(\xi)$ for
every Schwartz function $v$, where
$\widehat v(\xi)=\int_{\R^d} e^{-iX\cdot\xi}v(X)\dd X$.
If $v$ is only bounded, then $L_{d,s}v$ is defined in the sense of
distributions by
$\langle L_{d,s}v,\psi\rangle=\int_{\R^d}v L_{d,s}\psi\dd X$
for all $\psi\in C_c^\infty(\R^d)$.

To compute the principal value in \eqref{eqn:2-1}, we
integrate outside $B_\eps(X)$ and let $\eps\downarrow0$.
By making the changes of variables $Y=X+H$ and $Y=X-H$
and taking the average of the two integrals, we obtain
\begin{equation}\label{eqn:2-2}
    \begin{aligned}
    L_{d,s}v(X)&=-\frac{C_{d,s}}2
    \int_{\R^d}\frac{\Delta_H^2v(X)}{|H|^{d+\beta}}\dd H,\\
    \Delta_H^2v(X)&=v(X+H)+v(X-H)-2v(X).
    \end{aligned}
\end{equation}
If $v$ is bounded on $\R^d$ and is of class $C^2$ with bounded
Hessian in $B_1(X)$, then by Taylor's formula we have
\begin{align*}
    |\Delta_H^2v(X)|\leq
    \begin{cases}
    \|D^2v\|_{L^\infty(B_1(X))}|H|^2,& |H|<1,\\
    4\|v\|_\infty,& |H|\geq1.
    \end{cases}
\end{align*}
Since $0<\beta<2$, by using polar coordinates we obtain
\begin{align*}
    \int_0^1 r^{1-\beta}\dd r=\frac1{2-\beta},\qquad
    \int_1^\infty r^{-1-\beta}\dd r=\frac1\beta .
\end{align*}
Hence the integral in \eqref{eqn:2-2} converges absolutely.
For any test function $\psi$, we also have $L_{d,s}\psi\in L^1$.
Indeed, Taylor's formula with integral remainder yields
\begin{align*}
    \Delta_H^2\psi(X)&=\int_{-1}^1(1-|t|)H^{\mathsf T}D^2\psi(X+tH)H\dd t,\\
    \|\Delta_H^2\psi\|_1&\leq\min\{|H|^2\|D^2\psi\|_1,4\|\psi\|_1\}.
\end{align*}
The two radial integrals above therefore bound the $L^1$ norm
in \eqref{eqn:2-2}. Omitting $|H|<\eps$ changes the result in $L^1$
by at most $C\|D^2\psi\|_1\int_0^\eps r^{1-\beta}\dd r$.
Since the truncated kernel is symmetric, we may interchange $v$
and $\psi$ in the integral before passing to the limit.
If $v$ is bounded on $\R^d$ and of class $C^2$ in an open region $D$,
we take $\psi\in C_c^\infty(D)$. On the support of $\psi$, the estimate
for small $H$ holds uniformly for $|H|<\delta$ with
$0<\delta<\dist(\operatorname{supp}\psi,D^c)$. For $|H|\geq\delta$
we use $4\|v\|_\infty$. Hence the two definitions agree in $D$.

In particular, if $v$ attains its minimum at $P$ and $v(P)=0$, then
\begin{align}\label{eqn:2-3}
    L_{d,s}v(P)=-C_{d,s}\int_{\R^d}
    \frac{v(Y)}{|P-Y|^{d+\beta}}\dd Y\leq0 .
\end{align}
Since the kernel is strictly positive, equality holds only when
$v=0$ almost everywhere. We shall use this form of the strong
minimum principle several times. If $v\in C^{1,\eta}$ in a
neighborhood of $P$ and $1+\eta>\beta$, the same conclusion holds,
since the second difference is $O(|H|^{1+\eta})$.

Suppose that $v$ depends on only $k$ of its $d$ variables.
To integrate in the remaining variables, we use Euler's beta integral
(see \href{https://dlmf.nist.gov/5.12.E1}{DLMF~(5.12.1)} and
\href{https://dlmf.nist.gov/5.12.E3}{(5.12.3)}). For $p,q>0$, we have
\begin{align}\label{eqn:2-4}
    \mathrm B(p,q)=\int_0^1 t^{p-1}(1-t)^{q-1}\dd t
    =\int_0^\infty\frac{u^{p-1}}{(1+u)^{p+q}}\dd u
    =\frac{\Gamma(p)\Gamma(q)}{\Gamma(p+q)} .
\end{align}
For $m\geq1$, $b>0$ and $\nu>m/2$, we use polar coordinates and
substitute $u=r^2/b^2$. Since $|\mathbb S^{m-1}|=2\pi^{m/2}/\Gamma(m/2)$,
by \eqref{eqn:2-4} we obtain
\begin{equation}\label{eqn:2-5}
    \begin{aligned}
    \int_{\R^m}(b^2+|Y|^2)^{-\nu}\dd Y
    &=\frac{|\mathbb S^{m-1}|}{2}b^{m-2\nu}
    \mathrm B(m/2,\nu-m/2)\\
    &=\pi^{m/2}\frac{\Gamma(\nu-m/2)}{\Gamma(\nu)}b^{m-2\nu}.
    \end{aligned}
\end{equation}
Taking $m=d-k$, $b=|X|$ and $\nu=(d+\beta)/2$ in \eqref{eqn:2-5},
we have, for all $1\leq k<d$ and $X\in\R^k\setminus\{0\}$,
\begin{align}\label{eqn:2-6}
    C_{d,s}\int_{\R^{d-k}}
    (|X|^2+|Y|^2)^{-(d+2s)/2}\dd Y
    =C_{k,s}|X|^{-k-2s}.
\end{align}
Here we used the equality
$C_{d,s}\pi^{(d-k)/2}\Gamma(k/2+s)/\Gamma(d/2+s)=C_{k,s}$.
If $v(X,Y)=w(X)$ with $w$ bounded on $\R^k$ and of class $C^2$ near $X$,
then the second difference is independent of the last $d-k$ increments.
By absolute convergence in \eqref{eqn:2-2}, Fubini's theorem and
\eqref{eqn:2-6}, we have $L_{d,s}v(X,Y)=L_{k,s}w(X)$.
Since an orthogonal change of variables preserves distances,
the conclusion holds for any choice of orthogonal coordinates.

The energy $K_{d,s}$ corresponding to $L_{d,s}$ is defined by
\begin{align*}
    K_{d,s}(v)=\frac{C_{d,s}}4\iint_{\R^d\times\R^d}
    \frac{(v(X)-v(Y))^2}{|X-Y|^{d+2s}}\dd X\dd Y
\end{align*}
whenever the integral is finite. By a bounded classical solution we
mean a function which is bounded on the whole space, is locally of
class $C^2$ in the domain of the equation and satisfies the equation
at every point of this domain.

Since $F$ attains its minimum at both endpoints, by \eqref{asm:1-1}
we have $f(\pm1)=0$. By the continuity of $f'$ and the positivity
of $f'(\pm1)$, we may choose $-1<\alpha_-<\alpha<1$ and $\lambda_0>0$
such that
\begin{align}\label{eqn:2-7}
    f'\geq2\lambda_0\quad\textnormal{on }[-1,\alpha_-]\cup[\alpha,1].
\end{align}
Integrating $f'$ from either endpoint and using \eqref{eqn:2-7}, we obtain
\begin{equation}\label{eqn:2-8}
    \begin{aligned}
    f(t)&=\int_{-1}^t f'(u)\dd u\geq 2\lambda_0(1+t)
    &&(-1\leq t\leq\alpha_-),\\
    f(t)&=-\int_t^1 f'(u)\dd u\leq-2\lambda_0(1-t)
    &&(\alpha\leq t\leq1).
    \end{aligned}
\end{equation}
In particular, every zero of $f$ in $(-1,1)$ belongs to
$(\alpha_-,\alpha)$. Throughout the paper, $C$ denotes a positive constant
which may vary from line to line and may depend on $n,s,c$, the fixed
potential $F$ and the chosen levels. We specify any additional
dependence when uniformity is needed.

\subsection{The Poisson extension and its conormal derivative}

In this subsection we derive the estimates for the extension which
we shall use in \textbf{Section~\ref{sec:5}}. We denote the extension variable
by $y>0$ and the height of the wave by $z$.
Let's define $d_s=2^{2s-1}\Gamma(s)/\Gamma(1-s)$.
For any bounded function $v$ on $\R^d$, its Poisson extension is defined by
\begin{equation}\label{eqn:2-9}
    \begin{split}
    V(X,y)&=P_y^{(d)}*v(X),\\
    P_y^{(d)}(X)&=\frac{\Gamma((d+2s)/2)}{\pi^{d/2}\Gamma(s)}
    \frac{y^{2s}}{(|X|^2+y^2)^{(d+2s)/2}}.
    \end{split}
\end{equation}
Taking $\nu=d/2+s$ in \eqref{eqn:2-5} with $(m,b)=(d,y)$ and
$(m,b)=(d-k,\sqrt{|X|^2+y^2})$, respectively, we obtain
\begin{align*}
    \int_{\R^d}P_y^{(d)}(X)\dd X&=
    \frac{\Gamma(d/2+s)y^{2s}}{\pi^{d/2}\Gamma(s)}
    \frac{\pi^{d/2}\Gamma(s)y^{-2s}}{\Gamma(d/2+s)}=1,\\
    \int_{\R^{d-k}}P_y^{(d)}(X,Y)\dd Y
    &=\frac{\Gamma(k/2+s)y^{2s}}{\pi^{k/2}\Gamma(s)(|X|^2+y^2)^{k/2+s}}
    =P_y^{(k)}(X).
\end{align*}
By the extension theorem of Caffarelli and Silvestre
\cite[Sections~2--3]{CSext}, with the normalization in
\cite[Theorem~3.1, Proposition~3.7 and Remark~3.11]{CSireI}, we have
\begin{align}\label{eqn:2-10}
    \operatorname{div}(y^a\nabla V)=0,\qquad V(\cdot,0)=v,
    \qquad -d_s\lim_{y\downarrow0}y^aV_y=L_{d,s}v.
\end{align}
If $v$ is bounded, then $V(\cdot,y)$ converges to $v$ at every Lebesgue
point and in the sense of distributions. The last equality holds in
the sense of distributions as well. We shall verify below that the
convergence is locally uniform if $v$ is also locally of class $C^2$.

For $v\in H^s(\R^d)$, the extension energy identity
\cite[Section~3.2]{CSext} reads
\begin{align}\label{eqn:2-11}
    K_{d,s}(v)=\frac{d_s}{2}\int_{\R^d}\int_0^\infty
    y^a|\nabla V|^2\dd y\dd X.
\end{align}
The factor $1/2$ agrees with our choice of $K_{d,s}$. By the weak
formulation in~\cite[Section~3.1]{CSireI} and symmetry in $X,Y$,
\begin{align*}
    d_s\int_{\R^{d+1}_+}y^a|\nabla V|^2\dd X\dd y
    =\langle L_{d,s}v,v\rangle_{H^{-s},H^s}=2K_{d,s}(v).
\end{align*}
The one-dimensional solution $q$ does not belong to $L^2$.
We shall justify the same equality for $q$ in \textbf{Lemma~\ref{lem:2-1}}.

In order to estimate the derivatives of $V$, we write $P_y=P_y^{(d)}$
and, for fixed $y$, take the norms with respect to $X$.
Since $P_y(X)=y^{-d}P_1(X/y)$, we have
\begin{align*}
    \nabla_XP_y(X)=y^{-d-1}\nabla P_1(X/y),\qquad
    \partial_yP_y(X)=-y^{-d-1}(dP_1(\zeta)+\zeta\cdot\nabla P_1(\zeta)),
    \quad\zeta=X/y .
\end{align*}
By \eqref{eqn:2-9}, the functions of $\zeta$ on the right are integrable.
Differentiating once more with respect to $X$ and changing variables
in the integrals, we obtain
\begin{align}\label{eqn:2-12}
    \|\nabla_XP_y\|_1+\|\partial_yP_y\|_1\leq Cy^{-1},
    \qquad \|D_X^2P_y\|_1\leq Cy^{-2}.
\end{align}
If $v$ has bounded $C^2$ norm on the whole space, then with $C$
depending also on this norm, we claim that
\begin{align}\label{eqn:2-13}
    |\nabla_XV|\leq C\min(1,y^{-1}),\qquad
    |V_y|\leq
    \begin{cases}Cy^{2s-1},&0<y\leq1,\\ C/y,&y\geq1.\end{cases}
\end{align}
Indeed, since we may differentiate either factor in the convolution,
we have
\begin{align*}
    \|\nabla_XV\|_\infty
    \leq\min\bigl\{\|P_y\|_1\|\nabla v\|_\infty,\,
    \|\nabla_XP_y\|_1\|v\|_\infty\bigr\}.
\end{align*}
On the other hand, by \eqref{eqn:2-12}, we have $|V_y|\leq C/y$.
It remains to estimate $V_y$ for small $y$.
Let's define $p_{d,s}=\Gamma(d/2+s)/(\pi^{d/2}\Gamma(s))$.
Differentiating the kernel in \eqref{eqn:2-9} with respect to $y$ yields
\begin{align*}
    N_y(H)&:=-d_sy^{1-\beta}\partial_yP_y(H)\\
    &=-\frac{d_s p_{d,s}}{(|H|^2+y^2)^{(d+\beta)/2}}
    \left(\beta-\frac{(d+\beta)y^2}{|H|^2+y^2}\right).
\end{align*}
Since $\Gamma(1-s)=s|\Gamma(-s)|$, we have
$\beta d_s p_{d,s}=C_{d,s}$. It follows that
\begin{align*}
    \int N_y=0,\qquad |N_y(H)|\leq C|H|^{-d-\beta},\qquad
    N_y(H)\longrightarrow N_0(H):=-C_{d,s}|H|^{-d-\beta}\quad(H\ne0).
\end{align*}
The first equality follows by differentiating $\int P_y=1$ for $y>0$.
Since $N_y$ is an even function, we obtain
\begin{align*}
    -d_sy^a V_y(X,y)
    =\int_{\R^d}N_y(H)[v(X-H)-v(X)]\dd H
    =\frac12\int_{\R^d}N_y(H)\Delta_H^2v(X)\dd H .
\end{align*}
By \eqref{eqn:2-2} and dominated convergence, we have
\begin{align}\label{eqn:2-14}
    \|-d_sy^a V_y-L_{d,s}v\|_\infty
    \leq C\int_{\R^d}|N_y-N_0|\min(|H|^2,1)\dd H\longrightarrow0 .
\end{align}
In particular, $y^a|V_y|\leq C$ for all $0<y\leq1$, which proves
\eqref{eqn:2-13}. If $v$ is bounded and only locally of class $C^2$,
we may take the supremum over any compact subset and use the bound
for $D^2v$ on its unit neighborhood. For the trace itself, if $K$ is
compact and $0<\rho<1$, then
\begin{align*}
    \sup_{X\in K}|V(X,y)-v(X)|
    &\leq \sup_{\substack{X\in K\\ |H|\leq\rho}}|v(X-H)-v(X)|
       +2\|v\|_\infty\int_{|H|>\rho/y}P_1(H)\dd H .
\end{align*}
Letting $y\downarrow0$ and using uniform continuity as $\rho\downarrow0$,
we obtain local uniform convergence.
For any test function $\psi$,
the same argument applies in $L^1$ since $\|\Delta_H^2\psi\|_1\leq
C_\psi\min(|H|^2,1)$. By duality we obtain the distributional
convergence for bounded $v$.

If $v$ has bounded $C^2$ norm on $\R^d$, then by \eqref{eqn:2-13} we have for every $X$
\begin{align}\label{eqn:2-15}
    \int_0^\infty y^a|\nabla V(X,y)|^2\dd y
    \leq C\left(\int_0^1(y^{1-\beta}+y^{\beta-1})\dd y
    +\int_1^\infty y^{-1-\beta}\dd y\right)<\infty .
\end{align}

\subsection{The reference layer and its energy}

We recall the properties of the one-dimensional solution $q$ used
in \textbf{Section~\ref{sec:1}}. In particular, we shall express its energy
in terms of a single derivative of its extension.

\begin{lemma}\label{lem:2-1}
Assume that \eqref{asm:1-1} holds. For any $0<s<1$, there exists
an increasing solution $q$ of $L_{1,s}q+f(q)=0$ with
$q(\pm\infty)=\pm1$. Moreover, $q$ is unique up to translation and
$q'>0$. By a translation we may assume that $q(0)=\alpha$.
For all sufficiently large $|t|$, we have
\begin{align*}
    c_0|t|^{-2s}\leq 1-|q(t)|\leq C|t|^{-2s},\qquad
    0<q'(t)\leq C|t|^{-1-2s}.
\end{align*}
In particular, $m_s$ in \eqref{eqn:1-5} is finite, strictly positive
and independent of the translation of $q$ for all $0<s<1$.
If $s>1/2$, then $\sigma_s$ in \eqref{eqn:1-7} has the same properties.
In this case, if $Q=P_y^{(1)}*q$, then
\begin{align}\label{eqn:2-16}
    F(q(t))=\frac{d_s}{2}\int_0^\infty y^a(Q_t^2-Q_y^2)\dd y,
    \qquad \sigma_s=d_s\int_{\R}\int_0^\infty y^aQ_t^2\dd y\dd t.
\end{align}
\end{lemma}
\begin{proof}
To apply the results of Cabr\'e and Sire~\cite[Theorems~2.4 and~2.7]{CSireII},
we take $-f$ as the reaction and $F$ as the potential on $[-1,1]$.
By \eqref{asm:1-1}, we have
\begin{align*}
    F(t)>F(\pm1)=0\quad(-1<t<1),\qquad
    F'(\pm1)=0,\qquad (-f)'(\pm1)<0.
\end{align*}
Multiplying $-f$ by a smooth cutoff with compact support which is
equal to one in a neighborhood of $[-1,1]$, we obtain a function
of class $C^{1,\gamma}$ for any $\max(0,1-2s)<\gamma<1$.
Since it agrees with $-f$ on the range of $q$, the above results
yield the existence, uniqueness up to translation and decay estimates
for $q$. As pointed out by Cabr\'e and Sire in Remark~2.6,
the potential may have additional local wells. By
\textbf{Lemma~\ref{lem:A-1}} with zero drift, $q$ has bounded
$C^2$ norm on $\R$.

Since $q$ is increasing and connects the two minima of $F$, we have
\begin{align*}
    \|q'\|_1=q(+\infty)-q(-\infty)=2,\qquad
    0<m_s\leq\|q'\|_\infty\|q'\|_1=2\|q'\|_\infty.
\end{align*}
For $\beta>1$ we apply Palatucci, Savin and Valdinoci
\cite[Theorem~2 and (11)--(13)]{PSV} with potential $F$.
By \eqref{asm:1-1}, $F$ is of class $C^2$, vanishes only at its two
absolute minima and satisfies $F''(\pm1)>0$. Their increasing
minimizer $v$ has limits $\pm1$ and finite energy on the whole line.
In our notation their equation~(3) and the finiteness assertion read
\begin{align*}
    L_{1,s}v+\lambda f(v)=0,\qquad
    K_{1,s}(v)+\int_\R F(v)\dd t<\infty .
\end{align*}
Here $\lambda>0$ accounts for the normalization of the singular
integral. We only need its sign. For $b=\lambda^{-1/\beta}$ and
$w(t)=v(bt)$, the substitution $u'=bu$ in \eqref{eqn:2-1} yields
\begin{align*}
    L_{1,s}w(t)=b^\beta(L_{1,s}v)(bt)=-b^\beta\lambda f(w(t))=-f(w(t)).
\end{align*}
By uniqueness, $w$ is a translate of $q$. Changing both variables
in \eqref{eqn:1-7} and using $b^{1+\beta}b^{-2}=b^{\beta-1}$, we obtain
\begin{align*}
    0<\sigma_s=b^{\beta-1}K_{1,s}(v)+b^{-1}\int_\R F(v)\dd t<\infty .
\end{align*}
Both $m_s$ and $\sigma_s$ are unchanged
by translation.

We claim that \eqref{eqn:2-11} holds for $q$ if $\beta>1$, even though
$q$ does not belong to $L^2$. Let $0\leq\chi\leq1$ be a smooth function with
compact support such that $\chi=1$ on $[-1,1]$.
Let's define $\chi_L(t)=\chi(t/L)$ and $q_L=\chi_Lq$.
The difference of the values of $(1-\chi_L)q$ at $t$ and $u$ is
\begin{align*}
    (1-\chi_L(t))(q(t)-q(u))+q(u)(\chi_L(u)-\chi_L(t)).
\end{align*}
Since $|q|\leq1$, by squaring the above expression and integrating,
we obtain
\begin{align*}
    K_{1,s}(q-q_L)\leq
    \frac{C_{1,s}}2\iint_{\R^2}
    \frac{(1-\chi_L(t))^2(q(t)-q(u))^2}{|t-u|^{1+\beta}}\dd t\dd u
    +2L^{1-\beta}K_{1,s}(\chi).
\end{align*}
By the dominated convergence theorem the double integral tends to
zero. In the other term, the change of variables $t=Lx$, $u=Ly$
in the energy of $\chi_L$ introduces the factor
$L^2/L^{1+\beta}\to0$. If $Q_L=P_y^{(1)}*q_L$, then by
\eqref{eqn:2-11} applied to $q_L-q_M$ we have
\begin{align*}
    \frac{d_s}2\int_{\R^2_+} y^a|\nabla Q_L-\nabla Q_M|^2\dd t\dd y
    =K_{1,s}(q_L-q_M)\longrightarrow0\qquad(L,M\longrightarrow\infty).
\end{align*}
For every $y>0$, by \eqref{eqn:2-12} we may differentiate the
convolution and apply the dominated convergence theorem to obtain
$\nabla Q_L\to\nabla Q$ pointwise. Hence the limit in the weighted
$L^2$ space is $\nabla Q$. Letting $L\to\infty$ in
\eqref{eqn:2-11} for $q_L$, we obtain the desired equality for $q$.

We apply the Hamiltonian identity of Cabr\'e and Sire
\cite[Theorem~2.3(i) and Remark~3.11]{CSireI} to $Q$. In their
notation the boundary reaction is $g$ and the potential is $G$ with
$G'=-g$. Since $L_{1,s}q=-f(q)$, by \eqref{eqn:2-10} we have
\begin{align*}
    -(1+a)\lim_{y\downarrow0}y^a Q_y(t,y)
    &=-\frac{1+a}{d_s}f(q(t))=g(q(t)),\\
    G(v)-G(1)&=\frac{1+a}{d_s}F(v)\qquad(-1\leq v\leq1).
\end{align*}
The same cutoff as above ensures that $g\in C^{1,\gamma}(\R)$
with $\gamma>\max(0,a)$. Since $q'>0$ and $q(\pm\infty)=\pm1$,
the cited identity yields
\begin{align*}
    \frac{1+a}{2}\int_0^\infty y^a(Q_t^2-Q_y^2)\dd y
    =G(q(t))-G(1)=\frac{1+a}{d_s}F(q(t)).
\end{align*}
Multiplication by $d_s/(1+a)$ yields the first identity in \eqref{eqn:2-16}.
Substituting the expression for $F(q)$ in the definition of $\sigma_s$,
we obtain
\begin{align*}
    \begin{aligned}
    \sigma_s
    &=\frac{d_s}2\int_\R\int_0^\infty
    y^a\bigl[(Q_t^2+Q_y^2)+(Q_t^2-Q_y^2)\bigr]\dd y\dd t\\
    &=d_s\int_\R\int_0^\infty y^a Q_t^2\dd y\dd t.
    \end{aligned}\qedhere
\end{align*}
\end{proof}

\subsection{Sliding the stationary layer}

We compare a stationary solution with $q$ from above and a traveling
wave with $q$ from below. At a minimum or a maximum $P$ we apply
\eqref{eqn:2-3} to $v-v(P)$ or $v(P)-v$, respectively.
By \textbf{Lemma~\ref{lem:A-1}}, every constant limit $\ell$ of
translates on domains exhausting the whole space satisfies $f(\ell)=0$.

\begin{lemma}\label{lem:2-2}
Suppose that the following functions are continuous, take values in
$[-1,1]$ and satisfy their equations in the classical sense.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $D\subset\R^d$ is open, possibly $\R^d$, then
\begin{align*}
    L_{d,s}\phi+f(\phi)=0\ \textnormal{in }D,\quad
    \phi=-1\ \textnormal{on }D^c,\quad \lim_{|X|\longrightarrow\infty}\phi(X)=-1
    \quad\Longrightarrow\quad\phi\equiv-1 .
\end{align*}
\item For $k>0$ and $b\in\R\cup\{+\infty\}$, suppose
\begin{align*}
    L_{1,s}w-kw'+f(w)=0\quad(t<b),\qquad
    w=1\quad(t\geq b),\qquad w(+\infty)=1 .
\end{align*}
Then $w\equiv1$.
\end{enumerate}
\end{lemma}
\begin{proof}
\noindent (i) Suppose on the contrary that $\phi$ is nonconstant.
Since $\phi$ approaches $-1$ at infinity, it attains its maximum at
some point of $D$. If the maximum is $1$, then at this point we have
$L_{d,s}\phi=-f(1)=0$. By the strong maximum principle we would have
$\phi\equiv1$, a contradiction. Hence $\max\phi<1$.

We choose $A$ sufficiently large so that $B_A$ contains a maximum
point and $\phi\leq\alpha_-$ outside $B_A$. By \eqref{eqn:2-6},
or directly if $d=1$, the translates of $q$ satisfy
\begin{align*}
    q_\tau(X)=q(X_1+\tau),\qquad L_{d,s}q_\tau+f(q_\tau)=0.
\end{align*}
Let's consider the function $m(\tau)=\min_{\overline B_A}(q_\tau-\phi)$.
This function is continuous since
$|m(\tau)-m(\sigma)|\leq\|q'\|_\infty|\tau-\sigma|$.
Since $q_\tau\to\pm1$ uniformly on $\overline B_A$, we obtain
\begin{align*}
    m(-\infty)=-1-\max\phi<0,\qquad m(+\infty)=1-\max\phi>0.
\end{align*}
By the intermediate value theorem there exists some $\tau$ such that
$m(\tau)=0$. For this choice of $\tau$, let's define $v=q_\tau-\phi$.

We claim that $v$ is nonnegative in $\R^d$. If this is not true,
since $v>0$ on $D^c$ and $\displaystyle \liminf_{|X|\to\infty}v(X)\geq0$,
$v$ attains a negative minimum at some $P\in D\setminus\overline B_A$.
At this point we have $q_\tau(P)<\phi(P)\leq\alpha_-$. By
\eqref{eqn:2-7} and the minimum principle, we obtain
\begin{align*}
    0=L_{d,s}v(P)-\int_{q_\tau(P)}^{\phi(P)}f'(u)\dd u
    \leq 2\lambda_0\bigl(q_\tau(P)-\phi(P)\bigr)<0.
\end{align*}
This contradiction proves that $v\geq0$ everywhere.
Since $m(\tau)=0$, there exists some $P\in\overline B_A$ such that
$v(P)=0$. We have $P\in D$ and
$L_{d,s}v(P)=f(\phi(P))-f(q_\tau(P))=0$.
By the strong minimum principle, $\phi=q_\tau$.
Since $q_\tau(re_1)\to1$ as $r\to\infty$, this contradicts the
assumption on the limit of $\phi$ at infinity.

\noindent (ii) Let's define $q_\tau(t)=q(t+\tau)$ and $v_\tau=w-q_\tau$.
It suffices to prove that $v_\tau\geq0$ for all $\tau\in\R$.
Since $k>0$ and $q'>0$, by subtracting the equations we obtain
\begin{align*}
    (L_{1,s}-k\partial_t)v_\tau
    &= -f(w)-\bigl(-f(q_\tau)-kq_\tau'\bigr),\\
    (L_{1,s}-k\partial_t)v_\tau+f(w)-f(q_\tau)
    &=kq_\tau'>0\qquad(t<b).
\end{align*}
Since $w\geq-1$ and $w(+\infty)=1$, we have
\begin{align*}
    \liminf_{t\longrightarrow-\infty}v_\tau(t)\geq0,\qquad
    \lim_{t\longrightarrow+\infty}v_\tau(t)=0.
\end{align*}
If $v_\tau$ takes a negative value, then it attains its minimum
at some $t<b$. At this point we have $v_\tau'=0$, $L_{1,s}v_\tau\leq0$
and $w<q_\tau$. If $q_\tau\leq\alpha_-$ or $w\geq\alpha$, then
\eqref{eqn:2-7} holds throughout $[w,q_\tau]$. Consequently,
\begin{align*}
    0<kq_\tau'\leq f(w)-f(q_\tau)
    =-\int_w^{q_\tau}f'(u)\dd u\leq 2\lambda_0 v_\tau<0.
\end{align*}
This is impossible. Since $w(+\infty)=1$, there exists some $A$
such that $w\geq\alpha$ on $[A,\infty)$. At any point of negative
minimum we must therefore have
\begin{align*}
    q_\tau(t)>\alpha_-,\quad w(t)<\alpha
    \quad\Longrightarrow\quad q^{-1}(\alpha_-)-\tau<t<A .
\end{align*}
Suppose that $v_T$ takes a negative value. For every $\tau\leq T$,
all negative minima of $v_\tau$ lie in the fixed compact interval
$J=[q^{-1}(\alpha_-)-T,A]$. We also have $w>-1$. Indeed, at any
point where $w=-1$ we would have $t<b$, $w'=0$ and
$L_{1,s}w=-f(-1)=0$, so \eqref{eqn:2-3} would imply $w\equiv-1$.

As in part (i), $m(\tau)=\min_J v_\tau$ is continuous. Since
$q_\tau\to-1$ uniformly on $J$ as $\tau\to-\infty$, we have
\begin{align*}
    m(-\infty)=\min_J(w+1)>0>m(T).
\end{align*}
Hence $m(\tau_*)=0$ for some $\tau_*<T$. Since a negative minimum
would lie in $J$, we have $v_{\tau_*}\geq0$ everywhere. At a zero
$t_*\in J$ we have $w(t_*)=q_{\tau_*}(t_*)<1$, so $t_*<b$ and
$v_{\tau_*}'(t_*)=0$. By \eqref{eqn:2-3} we obtain
\begin{align*}
    0\geq L_{1,s}v_{\tau_*}(t_*)=kq_{\tau_*}'(t_*)>0 .
\end{align*}
This contradiction proves $w(t)\geq q(t+T)$ for every $T$.
Letting $T\to+\infty$, we conclude that $w\equiv1$.
\end{proof}

\subsection{A radial comparison function}

In the construction of the traveling wave, we need to exclude
constant limits of translates with values in $(-1,1)$.
For this purpose we shall compare the solution with a radial
function which is larger than $\alpha$ at the origin.

\begin{lemma}\label{lem:2-3}
For any $d\geq1$, there exist a constant $L>0$ and
a continuous, radially nonincreasing function $b$ on $\R^d$ such that
\begin{align*}
    -1\leq b\leq b(0)<1,\qquad b(0)>\alpha,\qquad b=-1\ \textnormal{off }B_L,
    \qquad L_{d,s}b+f(b)<0\quad\textnormal{where }b\geq\alpha_- .
\end{align*}
Moreover, $b$ is of class $C^2$ in a neighborhood of $\{b\geq\alpha_-\}$.
\end{lemma}
\begin{proof}
We shall modify $q$ on the line so that the inequality is strict
wherever the modified function is at least $\alpha_-$.
Let $I\subset\{q<\alpha_-\}$ be a closed bounded interval with
nonempty interior. Since $\min_I(\alpha_--q)>0$ and $\min_I q'>0$,
we may choose a nonnegative smooth function $H$, supported in $I$
and not identically zero, and multiply it by a small positive
constant so that
\begin{align*}
    \|H\|_\infty<\min_I(\alpha_--q),\qquad
    \|H'\|_\infty<\min_I q'.
\end{align*}
It follows that $q+H$ is strictly increasing and $q+H<\alpha_-$ on $I$.
For $0<\eps<(1-\alpha)/2$, let's define
\begin{align*}
    B(t)=\max\{-1,q(t)+H(t)-\eps\},\qquad
    D(t)=B(t)-(q(t)-\eps).
\end{align*}
By the choice of $H$, the function $B$ is nondecreasing,
equals $-1$ for all sufficiently negative $t$ and tends to
$1-\eps$ at $+\infty$. Moreover, $D\geq H\geq0$ on $\R$.
If $B(t)\geq\alpha_-$, then $t\notin I$ and $D$ vanishes in a
neighborhood of $t$. At such a point, by the equation for $q$, we have
\begin{align*}
    L_{1,s}B(t)+f(B(t))
    &= f(q(t)-\eps)-f(q(t))
    -C_{1,s}\int_\R\frac{D(u)}{|t-u|^{1+\beta}}\dd u\\
    &\leq -\int_{q(t)-\eps}^{q(t)}f'(v)\dd v-J(t),\qquad
    J(t)=C_{1,s}\int_I\frac{H(u)}{|t-u|^{1+\beta}}\dd u .
\end{align*}
By increasing $q-\eps$ on $I$, we have decreased its fractional
Laplacian at $t$ by at least $J(t)$.
If $B(t)\geq\alpha$, then by \eqref{eqn:2-7} the difference of the
reaction terms is at most $-2\lambda_0\eps$.
If $\alpha_-\leq B(t)\leq\alpha$, then by the choice of $\eps$ we have
\begin{align*}
    t\in K=\left[q^{-1}(\alpha_-),q^{-1}\bigl((1+\alpha)/2\bigr)\right],
    \qquad
    J(t)\geq
    \frac{C_{1,s}\int_I H(u)\dd u}
    {(\max_{v\in K,\,u\in I}|v-u|)^{1+\beta}}=:j_0>0 .
\end{align*}
Since $j_0$ is independent of $\eps$, we can choose $\eps$ so small that
$\eps\|f'\|_{L^\infty([-1,1])}<j_0/2$.
It follows that $L_{1,s}B+f(B)\leq-j_0/2$ in this case.
In particular, the required strict inequality holds in both cases.

To construct the radial function, let's define
$\rho(X)=\sqrt{1+|X|^2}$ and $b_N(X)=B(N-\rho(X))$.
Since $B$ is nondecreasing, $b_N$ is radially nonincreasing
and equals $-1$ outside a ball. Moreover,
$b_N(0)=B(N-1)\to1-\eps>\alpha$ as $N\to\infty$.
The function $b_N$ is of class $C^2$ in a neighborhood of
$\{b_N\geq\alpha_-\}$, since $B=q-\eps$ near the corresponding
points on the line.

We claim that $b_N$ satisfies the desired differential inequality
for all sufficiently large $N$. Otherwise, there exist a sequence
$N\to\infty$ and points $X_N$ such that
\begin{align*}
    b_N(X_N)\geq\alpha_-,\qquad
    L_{d,s}b_N(X_N)+f(b_N(X_N))\geq0.
\end{align*}
Let's define $t_N=N-\rho(X_N)$. Since $B(t_N)\geq\alpha_->-1$
and $B<\alpha_-$ on $I$, we have
\begin{align*}
    q(t_N)-\eps=B(t_N)\geq\alpha_-,\qquad
    t_N\geq t_0:=q^{-1}(\alpha_-+\eps)>q^{-1}(\alpha_-).
\end{align*}
Passing to a subsequence we may assume that $t_N\to t\in\R\cup\{+\infty\}$.
By the definition of $b_N$, we have
\begin{align*}
    b_N(X_N+Y)=B\bigl(t_N-[\rho(X_N+Y)-\rho(X_N)]\bigr).
\end{align*}
If $t$ is finite, then $|X_N|\to\infty$. Passing to a further
subsequence, we may assume that $X_N/|X_N|\to e$. For each fixed $Y$,
\begin{align*}
    \rho(X_N+Y)-\rho(X_N)
    =\frac{2X_N\cdot Y+|Y|^2}{\rho(X_N+Y)+\rho(X_N)}\longrightarrow e\cdot Y .
\end{align*}
If $t=+\infty$, it suffices to observe that the absolute value of
the difference on the left is at most $|Y|$.
In either case the translates converge pointwise to the function
defined by
\begin{align*}
    b_*(Y)=
    \begin{cases}
    B(t-e\cdot Y),&t\in\R,\\
    1-\eps,&t=+\infty .
    \end{cases}
\end{align*}
Since $I$ lies to the left of $t_0$ and $q(t_0)-\eps=\alpha_->-1$,
we may choose $\delta>0$ such that $B=q-\eps$ on $[t_0-\delta,\infty)$.
For $|Y|<\delta$, we have $N-\rho(X_N+Y)\geq t_0-|Y|$.
By the bounds for $q',q''$ in
\textbf{Lemma~\ref{lem:A-1}} and the inequalities
$|\nabla\rho|\leq1$, $|D^2\rho|\leq C$, we have
\begin{align*}
    |\Delta_Y^2 b_N(X_N)|\leq C\min\{|Y|^2,1\}.
\end{align*}
By the dominated convergence theorem in \eqref{eqn:2-2} and
the identity \eqref{eqn:2-6}, we obtain
\begin{align*}
    0\leq L_{d,s}b_*(0)+f(b_*(0))=
    \begin{cases}
    L_{1,s}B(t)+f(B(t)),& t\in\R,\\
    f(1-\eps),&t=+\infty .
    \end{cases}
\end{align*}
If $t$ is finite, then $B(t)\geq\alpha_-$ and the right hand side is
strictly negative by the inequality for $B$. If $t=+\infty$, the
right hand side equals $-\int_{1-\eps}^1 f'(v)\dd v\leq-2\lambda_0\eps$.
In either case we arrive at a contradiction. Hence we may choose
$b=b_N$ for any sufficiently large $N$.
\end{proof}

We now compare translates of a solution of \eqref{eqn:1-2} with the
function constructed in \textbf{Lemma~\ref{lem:2-3}}.

\begin{corollary}\label{cor:2-1}
Let $b,L$ be as in \textbf{Lemma~\ref{lem:2-3}} in dimension $n+1$.
We fix $P=(x_0,z_0)$ and $z_{\rm top}\in\R\cup\{+\infty\}$. Suppose that
$v\colon\R^{n+1}\to[-1,1]$ is continuous on
$\overline B_L^n(x_0)\times\R$, nondecreasing in $z$ there, and
solves \eqref{eqn:1-2} in $B_L^n(x_0)\times(-\infty,z_{\rm top})$.
Assume $v=1$ for $z\geq z_{\rm top}$ if $z_{\rm top}<\infty$, or
$v(\cdot,z)\to1$ uniformly on $\overline B_L^n(x_0)$ as $z\to\infty$
if $z_{\rm top}=+\infty$. Then we have
\begin{align}\label{eqn:2-17}
    \min_{\overline B_L(P)}v>\alpha_-\quad\Longrightarrow\quad
    v(P)\geq b(0)>\alpha .
\end{align}
If \eqref{eqn:2-17} holds at every center, then it also holds for
every successive locally uniform limit of translates. In particular,
if such a limit is a constant solution, then it is either $-1$ or $1$.

Under the same assumption, suppose that a successive
locally uniform limit of translates solves
\eqref{eqn:1-2} of the form $\Phi(X)=\varphi(e\cdot X)$,
where $|e|=1$ and $\varphi$ is nondecreasing.
Then $\varphi(\pm\infty)\in\{-1,1\}$. If $e\cdot e_z>0$,
then $\varphi$ is constant.
\end{corollary}
\begin{proof}
Suppose that the inequality on the left of \eqref{eqn:2-17} holds.
For any $\tau\geq0$, let's define
\begin{align*}
    v_\tau(Y)=v(P+\tau e_z+Y),\qquad
    m(\tau)=\min_{\overline B_L}(v_\tau-b).
\end{align*}
We claim that $m(0)>0$. In fact, $m$ is continuous since
$|m(\tau)-m(\sigma)|\leq\max_{\overline B_L}|v_\tau-v_\sigma|$.
For either choice of $z_{\rm top}$, we have $v_\tau\to1$ uniformly on
$\overline B_L$. Hence $m(\tau)\to1-b(0)>0$.
If $m(0)\leq0$, then by continuity there exists some $\tau\geq0$
such that $m(\tau)=0$. Since $v$ is nondecreasing in $z$ in the
cylinder, for this choice of $\tau$ we have
\begin{align*}
    v_\tau\geq b\ \textnormal{on }\R^{n+1},\qquad
    \min_{\overline B_L}v_\tau\geq\min_{\overline B_L}v_0>\alpha_-.
\end{align*}
Here we used the fact that $v_\tau\geq-1=b$ outside $B_L$. Let $Y_*$ be a point in $\overline B_L$ at which
$v_\tau-b$ attains its minimum. Since $b=-1$ on the boundary,
$Y_*$ belongs to $B_L$. Moreover, $v_\tau(Y_*)=b(Y_*)<1$, so the
point of contact lies below the top if $z_{\rm top}$ is finite.
Applying \eqref{eqn:2-3} to $v_\tau-b$ at $Y_*$ and using
\textbf{Lemma~\ref{lem:2-3}}, we obtain
\begin{align*}
    0\leq c(v_\tau)_z(Y_*)=L_{n+1,s}v_\tau(Y_*)+f(v_\tau(Y_*))
    \leq L_{n+1,s}b(Y_*)+f(b(Y_*))<0.
\end{align*}
This contradiction proves the claim. Taking $Y=0$ in the inequality
$v_0(Y)>b(Y)$ on the ball, we obtain \eqref{eqn:2-17}.

Since \eqref{eqn:2-17} is invariant under translations, it suffices
to show that it holds in the limit under locally uniform convergence.
If $v_j\to v_*$ locally uniformly, then
\begin{align*}
    \left|\min_{\overline B_L(P)}v_j-\min_{\overline B_L(P)}v_*\right|
    \leq \max_{\overline B_L(P)}|v_j-v_*|\to0.
\end{align*}
If $\alpha_-$ is strictly smaller than the minimum of $v_*$ on the ball,
then $v_j(P)\geq b(0)$ for all sufficiently large $j$.
Letting $j\to\infty$, we obtain $v_*(P)\geq b(0)$.
The same argument applies to each successive limit.

If such a limit is a constant solution $\ell\in(-1,1)$, then
$f(\ell)=0$. By \eqref{eqn:2-7} we must have
$\alpha_-<\ell<\alpha$. On the other hand, by \eqref{eqn:2-17}
we have $\ell\geq b(0)>\alpha$, a contradiction.

For the last assertion, if $|X|\leq A$, then
\begin{align*}
    \varphi(t-A)\leq\Phi(X+te)\leq\varphi(t+A).
\end{align*}
As $t\to\pm\infty$, both bounds tend to $\varphi(\pm\infty)$.
By \textbf{Lemma~\ref{lem:A-1}}, these locally uniform limits solve
\eqref{eqn:1-2}, so each is $-1$ or $1$. If $e\cdot e_z>0$,
then by \eqref{eqn:2-6},
\begin{align*}
    L_{1,s}\varphi-k\varphi'+f(\varphi)=0,\qquad
    k=c(e\cdot e_z)>0.
\end{align*}
If $\varphi(+\infty)=-1$, then $\varphi\equiv-1$ by monotonicity.
If $\varphi(+\infty)=1$, then $\varphi\equiv1$ by
\textbf{Lemma~\ref{lem:2-2}}(ii) with $b=+\infty$.
\end{proof}

\section{Existence of cylindrically symmetric traveling waves}\label{sec:3}

In this section we prove \textbf{Theorem~\ref{thm:1-1}}. For each positive integer
$R$, we consider equation \eqref{eqn:1-2} in the half-cylinder
$\Omega_R=B_R^n\times(-\infty,0)$. We prescribe the value $1$ for
$z\geq0$ and the value $-1$ for $z<0$, $|x|\geq R$.
If $W_R$ is the solution constructed below, we will show that there
exists some $a_R>0$ such that
\begin{align*}
    W_R(0,-a_R)=\alpha,\qquad
    U_R(x,z)=W_R(x,z-a_R),\qquad U_R(0,0)=\alpha .
\end{align*}
The equation for $U_R$ holds in $B_R^n\times(-\infty,a_R)$. In order to
obtain a solution in the whole space, we need to show that $a_R\to\infty$
as $R\to\infty$.

\subsection{Solutions in a half-cylinder}

\begin{lemma}\label{lem:3-1}
Assume \eqref{asm:1-1}, $n\geq1$, $0<s<1$ and $c>0$.
For each positive integer $R$, there exists a classical solution $W_R$
of \eqref{eqn:1-2} in $\Omega_R$ such that $-1<W_R<1$ in $\Omega_R$,
$W_R=1$ for $z\geq0$ and $W_R=-1$ for $z<0$, $|x|\geq R$.
Moreover, $W_R$ is radial in $x$, nonincreasing in $|x|$ and
nondecreasing in $z$ and $R$.
If $b\in\R^n$ and $k$ is an integer with $|b|<k<R$, then
\begin{align}\label{eqn:3-1}
    W_{R-k}(x,z)\leq W_R(x+b,z)\leq W_{R+k}(x,z).
\end{align}
For $p=s/2$ and every $0<\delta<R$, we have in $\Omega_R$
\begin{align*}
    1-W_R\leq C_\delta(-z)^p\quad (|x|\leq R-\delta),\qquad
    1+W_R\leq C_\delta(R-|x|)^p\quad (z\leq-\delta).
\end{align*}
\end{lemma}

\begin{proof}
We use the method of monotone iteration. To this end, we approximate
$L_{d,s}$ by an operator with an integrable kernel, where $d=n+1$.
For $\eps>0$, let's define
\begin{align*}
    k_\eps(Y)=C_{d,s}\min\{\eps^{-d-\beta},|Y|^{-d-\beta}\},
    \qquad
    L_\eps v=\lambda v-k_\eps*v.
\end{align*}
Here $\lambda=\int_{\R^d} k_\eps(Y)\dd Y$ is finite since
$k_\eps$ is bounded and decays like $|Y|^{-d-\beta}$ at infinity.
For $M>\max\{0,\max_{[-1,1]}f'\}$, let's define
\begin{align*}
    H(t)=Mt-f(t),\qquad \kappa=M+\lambda,\qquad
    g[u]=k_\eps*u+H(u).
\end{align*}
Since $H'>0$ on $[-1,1]$ and $H(\pm1)=\pm M$, it follows from
$k_\eps\geq0$ that for $-1\leq u\leq v\leq1$ we have
\begin{align*}
    -\kappa=g[-1]\leq g[u]\leq g[v]\leq g[1]=\kappa .
\end{align*}

We start with $u_0=-1$ for $z<0$ and $u_0=1$ for $z\geq0$.
All the iterates have the prescribed exterior values.
For $x\in B_R$ and $z<0$, we solve
\begin{align*}
    -c\partial_z u_{m+1}+\kappa u_{m+1}=g_m,\qquad u_{m+1}(x,0^-)=1,
    \qquad
    g_m(x,z)=\begin{cases}
       g[u_m](x,z),&z<0,\\
       \kappa,&z\geq0 .
    \end{cases}
\end{align*}
Multiplying the above equation by $-e^{-\kappa z/c}/c$, we obtain
$\partial_z(e^{-\kappa z/c}u_{m+1})=-e^{-\kappa z/c}g_m/c$.
Integrating from $z$ to $0$ yields
\begin{align*}
    u_{m+1}(x,z)
    &=e^{\kappa z/c}+\frac1c\int_z^0
    e^{-\kappa(\tau-z)/c}g_m(x,\tau)\dd\tau\\
    &=\frac1c\int_0^\infty e^{-\kappa t/c}g_m(x,z+t)\dd t ,
\end{align*}
since $\frac\kappa c\int_{-z}^\infty e^{-\kappa t/c}\dd t=e^{\kappa z/c}$.
The last formula also holds for $z\geq0$.
If $|u_m|\leq1$, then $|g_m|\leq\kappa$ and
\begin{align*}
    |u_{m+1}|\leq\frac\kappa c\int_0^\infty e^{-\kappa t/c}\dd t=1.
\end{align*}
In particular $u_1\geq u_0$. Since $u_m\geq u_{m-1}$ implies
$g_m\geq g_{m-1}$, the integral formula yields $u_{m+1}\geq u_m$.
If $u_m$ is nondecreasing in $z$, so is $g[u_m]$ by translation
invariance, $k_\eps\geq0$ and $H'>0$. The extension by $\kappa$
preserves this order. Hence every $u_m$ is nondecreasing in $z$.

Since $\{u_m\}$ is nondecreasing and bounded, its pointwise limit
$W=W_{R,\eps}$ exists. By the dominated convergence theorem and
$k_\eps\in L^1$, for $x\in B_R$ and $z<0$ we have
\begin{align*}
    e^{-\kappa z/c}W(x,z)
    =1+\frac1c\int_z^0 e^{-\kappa\tau/c}g[W](x,\tau)\dd\tau .
\end{align*}
Hence $W(x,\cdot)$ is continuous up to $0$ from below. Since
$k_\eps\in L^1$, continuity of translations in $L^1$ implies that
$k_\eps*W$ is continuous. Differentiation in $z$ now yields
\begin{align*}
    -cW_z+\kappa W=k_\eps*W+MW-f(W)
    \quad\Longrightarrow\quad L_\eps W-cW_z+f(W)=0,
    \qquad W(x,0^-)=1.
\end{align*}

For the radial monotonicity, we use the following observation also
in \textbf{Section~\ref{sec:5}}. Let $K\geq0$ be integrable and
$v\geq0$ bounded and measurable on $\R^{n+1}$. Suppose their slices in $x$ are
radial and nonincreasing in $|x|$. By Felmer, Quaas and
Tan~\cite[Lemma~A.2]{FQT}, for almost every $t$ the convolution
in $x$ of $K(\cdot,z-t)$ and $v(\cdot,t)\mathbf1_{B_A^n}$ has the
same property, since both functions belong to $L^1(\R^n)$.
Integration in $t$ and monotone convergence as $A\to\infty$ yield
\begin{align*}
    \int_\R\int_{B_A^n} K(x-\xi,z-t)v(\xi,t)\dd\xi\dd t
    \ \uparrow\ (K*v)(x,z)\leq\|K\|_1\|v\|_\infty .
\end{align*}
Consequently $K*v$ is radial and nonincreasing in $|x|$.
Applying this observation to
\begin{align*}
    g[u_m]+\kappa=k_\eps*(u_m+1)+H(u_m)+M,
\end{align*}
we see by induction that $g_m$ and $u_{m+1}$ have this property.
Indeed, the integral formula preserves the order in $B_R$, and
$u_{m+1}=-1$ for $|x|\geq R$, $z<0$.

Suppose that one transverse ball is contained in another. The initial
functions $u_0$ agree. If the two functions at the $m$-th iteration
are ordered, then their right-hand sides $g_m$ have the same order.
By the integral formula the inequality holds for $u_{m+1}$ in the
smaller cylinder, and outside this cylinder it follows from the
exterior values. Since the construction is invariant under translations
in $x$, by induction and passage to the limit in $m$ we have
\begin{align*}
    B_{R-k}\subset B_R(-b)\subset B_{R+k}
    \quad\Longrightarrow\quad
    W_{R-k,\eps}(x,z)\leq W_{R,\eps}(x+b,z)\leq W_{R+k,\eps}(x,z).
\end{align*}

For fixed $R$, let's define $w_\eps(r,z)=W_{R,\eps}(re_1,z)$ on
$Q=(0,A)\times(-T,T)$. Since $|w_\eps|\leq1$ and $w_\eps$ is
monotone in each variable, every horizontal or vertical slice has
total variation at most $2$, including any jump at $r=R$ or $z=0$.
For $\psi\in C_c^1(Q)$ with $|\psi|\leq1$, by one-dimensional
integration by parts on the slices, we have
\begin{align*}
    \left|\int_Q w_\eps\partial_r\psi\dd r\dd z\right|
    &\leq\int_{-T}^{T}2\dd z=4T,\qquad
    \left|\int_Q w_\eps\partial_z\psi\dd r\dd z\right|
    \leq\int_0^A2\dd r=2A .
\end{align*}
Hence $\|w_\eps\|_{BV(Q)}\leq2AT+4T+2A$. By compactness in $BV$
on bounded Lipschitz domains~\cite[Theorem~3.23]{AFP} and a diagonal
argument over positive integers $A,T,R$, there exists a sequence
$\eps_j\downarrow0$ such that $w_{\eps_j}\to w_R$ in $L^1(Q)$
and almost everywhere for every $A,T,R$. Defining $W_R(x,z)=w_R(|x|,z)$ almost everywhere, we obtain by
polar coordinates
\begin{align*}
    \|W_{R,\eps_j}-W_R\|_{L^1(B_A^n\times(-T,T))}
    &=|\mathbb S^{n-1}|\int_Q |w_{\eps_j}-w_R|r^{n-1}\dd r\dd z\\
    &\leq|\mathbb S^{n-1}|A^{n-1}\|w_{\eps_j}-w_R\|_{L^1(Q)}\to0 .
\end{align*}
The same change of variables applied to the indicator of the
exceptional points in $Q$ shows that $W_{R,\eps_j}\to W_R$ almost
everywhere in $\R^d$.

We claim that $W_R$ solves equation \eqref{eqn:1-2} in $\Omega_R$.
For any $\varphi\in C_c^\infty(\Omega_R)$, by the symmetry of $k_\eps$
and integration by parts, we have
\begin{align*}
    0=\int_{\R^d} W L_\eps\varphi\dd X+
    \int_{\Omega_R}\bigl(cW\varphi_z+f(W)\varphi\bigr)\dd X.
\end{align*}
The difference $C_{d,s}|Y|^{-d-\beta}-k_\eps(Y)$ is nonnegative
and vanishes for $|Y|\geq\eps$. By Taylor's formula and translation
invariance, as in the estimate following \eqref{eqn:2-2}, we have
$\|\Delta_Y^2\varphi\|_1\leq\min\{|Y|^2\|D^2\varphi\|_1,4\|\varphi\|_1\}$.
Applying \eqref{eqn:2-2} and integrating in polar coordinates, we obtain
\begin{align*}
    \|L_{d,s}\varphi\|_1
    &\leq C\left(\|D^2\varphi\|_1\int_0^1 r^{1-\beta}\dd r
        +\|\varphi\|_1\int_1^\infty r^{-1-\beta}\dd r\right)\\
    &= C\left(\frac{\|D^2\varphi\|_1}{2-\beta}
        +\frac{\|\varphi\|_1}{\beta}\right)<\infty,\\
    \|(L_{d,s}-L_\eps)\varphi\|_1
    &\leq C\|D^2\varphi\|_1\int_0^\eps r^{1-\beta}\dd r
    =\frac{C\eps^{2-\beta}}{2-\beta}\|D^2\varphi\|_1 .
\end{align*}
For $\eps=\eps_j\to0$ it follows that
\begin{align*}
    \left|\int_{\R^d}(W L_\eps\varphi-W_RL_{d,s}\varphi)\dd X\right|
    &\leq \|(L_\eps-L_{d,s})\varphi\|_1\\
    &\quad+\int_{\R^d}|W-W_R|\,|L_{d,s}\varphi|\dd X\to0
\end{align*}
by the dominated convergence theorem. Since $f$ is Lipschitz continuous
on $[-1,1]$, the remaining terms converge by local $L^1$ convergence.
Hence $W_R$ is a distributional solution of \eqref{eqn:1-2}.
By \textbf{Lemma~\ref{lem:A-1}}, we may choose its classical representative
in $\Omega_R$. On $\Omega_R^c$ we choose the prescribed exterior
values, which agree almost everywhere with the limit. If $W_R$
attained either $1$ or $-1$ at an interior
point, both $(W_R)_z$ and $f(W_R)$ would vanish there. By the maximum
principle $W_R$ would be constant almost everywhere, which contradicts
the exterior conditions. Hence $-1<W_R<1$ in $\Omega_R$.

To prove the two boundary estimates, we construct a comparison
function for $W_{R,\eps}$ which can be used near both $z=0$ and
$|x|=R$. Let's define $p=s/2$, $b_0(t)=(t_+)^p$ and
$\psi(t)=\min\{b_0(t),1\}$. By Ros-Oton and Serra
\cite[Proposition~3.1]{ROS}, we have $L_{1,s}(b_0^2)=0$ for $t>0$
since $b_0^2(t)=(t_+)^s$. If $0<t<1$, then $\psi(t)=b_0(t)$ and
$\psi\leq b_0$ on $\R$. Using the identity
\begin{align*}
    2b_0(t)(b_0(t)-b_0(u))=b_0(t)^2-b_0(u)^2+(b_0(t)-b_0(u))^2,
\end{align*}
we obtain
\begin{align*}
    2t^p L_{1,s}\psi(t)
    &\geq 2t^p L_{1,s}b_0(t)
     = C_{1,s}\int_\R\frac{(b_0(t)-b_0(u))^2}{|t-u|^{1+\beta}}\dd u\\
    &\geq C_{1,s}t^{2p}\int_{-\infty}^0(t-u)^{-1-\beta}\dd u
     =\frac{C_{1,s}}\beta t^{2p-\beta}.
\end{align*}
For fixed $t>0$, the squared difference divided by the kernel
denominator is $O(|t-u|^{1-\beta})$ near $t$ and $O(|u|^{-1-s})$
at infinity. Both powers are integrable in the indicated regions.
Dividing by $2t^p$, we have
\begin{align*}
    L_{1,s}\psi(t)\geq a_p t^{p-\beta},\qquad
    a_p=\frac{C_{1,s}}{2\beta}>0\quad(0<t<1).
\end{align*}

Recall that $W=W_{R,\eps}$. For the operator $\mathcal A_\eps$
defined by $\mathcal A_\eps=L_\eps-c\partial_z+M$, we have
$\mathcal A_\eps W=H(W)$. In particular,
\begin{align*}
    \mathcal A_\eps(1\mp W)=M\mp H(W)\in[0,2M].
\end{align*}
Let $e\in\R^n$ be a unit vector. We estimate $1-W$ by the distance
to $z=0$, and $1+W$ by the distance to the plane $x\cdot e=R$.
The function $v$, the distance $\rho$ in $\Omega_R$ and a smooth
cutoff $0\leq\chi\leq1$ with bounded derivatives are chosen as follows.
\begin{align*}
    \begin{array}{c|c|c|c|c}
    v&\rho&\chi&\chi=0&\chi=1\\ \hline
    1-W&-z&\chi(x)& |x|\leq R-\delta & |x|\geq R\\
    1+W&R-x\cdot e&\chi(z)& z\leq-\delta & z\geq0
    \end{array}
\end{align*}
For the top estimate, $\chi$ is defined by $\chi(x)=\zeta(2(|x|-R)/\delta)$,
where $\zeta$ is smooth, $0\leq\zeta\leq1$, $\zeta=0$ on $(-\infty,-1]$
and $\zeta=1$ on $[0,\infty)$. Wherever $\chi$ varies, we have
$|x|\geq R-\delta/2>\delta/2$. Hence $|\nabla\chi|\leq C/\delta$ and
$|D^2\chi|\leq C/\delta^2$. For the lateral boundary we use $\zeta(z/\delta)$.

In either case, let's define $t=\rho+\sqrt\eps$ and $\Psi(X)=\psi(t(X))$.
If $X\in S=\Omega_R\cap\{\rho<1/4\}$, then $2\eps<t<1/2$ for all
sufficiently small $\eps$. Since $|\nabla\rho|=1$, by \eqref{eqn:2-6}
we have $L_{d,s}\Psi(X)=L_{1,s}\psi(t)$. Moreover,
\begin{align*}
    -c\partial_z\Psi=-cp t^{p-1}\partial_z\rho
    =\begin{cases}cp t^{p-1},&\rho=-z,\\0,&\rho=R-x\cdot e.\end{cases}
\end{align*}
If $|Y|\leq\eps$, then $t/2\leq t(X+Y)\leq3t/2<1$.
By the same estimate for second differences as above, we have
\begin{align*}
    |(L_{d,s}-L_\eps)\Psi(X)|
    &\leq C\eps^{2-\beta}\sup_{B_\eps(X)}|D^2\Psi|
    \leq C\eps^{2-\beta}t^{p-2}\\
    &=Ct^{p-\beta}(\eps/t)^{2-\beta}
    \leq C\eps^{1-\beta/2}t^{p-\beta}.
\end{align*}
Since $1-\beta/2>0$ and $-c\partial_z\Psi\geq0$, we obtain
$\mathcal A_\eps\Psi\geq(a_p/2)t^{p-\beta}\geq a_p/2$ in $S$
for all sufficiently small $\eps$. On the other hand, by
$|\Delta_Y^2\chi|\leq C_\delta\min\{|Y|^2,1\}$, we have
$\|\mathcal A_\eps\chi\|_\infty\leq C_\delta$ uniformly in $\eps$.

We choose $A$ independent of $\eps,e$ such that
$A4^{-p}\geq2$ and $Aa_p/2\geq2M+2C_\delta$.
For $w$ defined by $w=v-A\Psi-2\chi$, we claim that $w\leq0$.
Indeed, we have
\begin{align*}
    \mathcal A_\eps w\leq2M-Aa_p/2+2C_\delta\leq0\quad\textnormal{in }S.
\end{align*}
On $\Omega_R\setminus S$ we have $\Psi\geq4^{-p}$. At each point
of $\Omega_R^c$, either $v=0$ or both $\chi=1$ and $v=2$.
Hence $w\leq0$ on $S^c$.
We also have $w(x,0^-)\leq0$ by the boundary condition at $z=0$.
For any $(x,z)\in S$, the segment joining $(x,z)$ to $(x,0)$ lies
in $S$ except for the endpoint $(x,0)$. Integrating
$-cw_z+\kappa w\leq k_\eps*w$ along this segment, we obtain
\begin{align*}
    w(x,z)&\leq e^{\kappa z/c}w(x,0^-)
    +\frac1c\int_z^0 e^{-\kappa(\tau-z)/c}
    (k_\eps*w)(x,\tau)\dd\tau\\
    &\leq\frac{\lambda}{\kappa}(1-e^{\kappa z/c})\|w_+\|_\infty .
\end{align*}
Here $\|w_+\|_\infty=\sup_{\R^d}\max(w,0)<\infty$. Taking the
supremum yields $\|w_+\|_\infty\leq(\lambda/\kappa)\|w_+\|_\infty$.
Since $\kappa=\lambda+M>\lambda$, we must have $w\leq0$.

Letting $\eps=\eps_j\downarrow0$, we obtain
$1\mp W_R\leq A\psi(\rho)+2\chi$ almost everywhere. By continuity,
for each fixed $e$ the inequality holds at every interior point
with the same constant $A$. If $x\ne0$, we choose $e=x/|x|$ in the
estimate for $1+W_R$. If $x=0$, we can take any unit vector $e$.
Since $\psi(\rho)\leq\rho^p$, the two estimates follow on
$\{\chi=0\}$ in the respective cases.

It remains to verify \eqref{eqn:3-1} and the monotonicity of $W_R$.
For any compact $K$ and fixed $b$, we have
\begin{align*}
    \|W_{R,\eps_j}(\cdot+b,\cdot)-W_R(\cdot+b,\cdot)\|_{L^1(K)}
    =\|W_{R,\eps_j}-W_R\|_{L^1(K+(b,0))}\to0.
\end{align*}
Since the sequence $\{\eps_j\}$ is the same for $R-k,R,R+k$,
we obtain \eqref{eqn:3-1} almost everywhere. The lateral boundary
estimate implies continuity across $|x|=R$ for $z<0$. Hence the
inequality holds everywhere for $z<0$, and for $z\geq0$ the three
functions are equal to $1$. The same argument applies to vertical
translations, rotations in $x$ and comparison of two different radii.

For $a_0>0$ and a unit vector $e\in\R^n$, if $x\cdot e>0$, then
\begin{align*}
    |x+a_0 e|^2-|x|^2=2a_0 x\cdot e+a_0^2>0,\qquad
    W_{R,\eps_j}(x+a_0e,z)\leq W_{R,\eps_j}(x,z).
\end{align*}
By local $L^1$ convergence and continuity, the same inequality holds
for $W_R$ when $z<0$. Taking $x=re$ and letting $r$ approach $0$
when necessary, we conclude that $W_R$ is nonincreasing in $r\geq0$.
For $z\geq0$ the assertion follows from $W_R=1$.
\end{proof}

\subsection{Passage to the whole space}

\begin{proof}[Proof of \textbf{Theorem~\ref{thm:1-1}}]
Let $W_R$ be the solution obtained in \textbf{Lemma~\ref{lem:3-1}}.
To choose $a_R$, we show that $W_R(x,z)\to-1$ as $z\to-\infty$
for each fixed $R$. Since $W_R$ is nondecreasing in $z$ and bounded,
the limit $\phi_R(x)=\lim_{z\to-\infty}W_R(x,z)$ exists. For
$T\to\infty$, we have
\begin{align*}
    V_T(x,z)=W_R(x,z-T),\qquad
    V_T(x,z)\longrightarrow\phi_R(x).
\end{align*}
The domains $B_R\times(-\infty,T)$ exhaust $B_R\times\R$, and
$V_T\to-1$ on $B_R^c\times\R$. For $\psi\in C_c^\infty(B_R\times\R)$,
by the $L^1$ estimate in the proof of \textbf{Lemma~\ref{lem:3-1}},
\begin{align*}
    |V_T(L_{n+1,s}\psi+c\psi_z)+f(V_T)\psi|
    \leq|L_{n+1,s}\psi|+c|\psi_z|+\max_{[-1,1]}|f|\,|\psi|\in L^1 .
\end{align*}
Since $\partial_z\phi_R=0$, by dominated convergence we have
\begin{align*}
    0=\lim_{T\to\infty}\int_{\R^{n+1}}
       [V_T(L_{n+1,s}\psi+c\psi_z)+f(V_T)\psi]\dd X
     =\int_{\R^{n+1}}[\phi_R L_{n+1,s}\psi+f(\phi_R)\psi]\dd X .
\end{align*}
Since $V_T$ is uniformly bounded, the interior estimate in
\textbf{Lemma~\ref{lem:A-1}} and pointwise convergence imply
$V_T\to\phi_R$ locally in $C^2$ in $B_R\times\R$.
By \eqref{eqn:2-6}, we obtain
\begin{align*}
    L_{n,s}\phi_R+f(\phi_R)=0\quad\textnormal{in }B_R,\qquad
    \phi_R=-1\quad\textnormal{on }B_R^c.
\end{align*}
Letting $T\to\infty$ in the lateral boundary estimate of
\textbf{Lemma~\ref{lem:3-1}} with $\delta=1/2$, we have
$0\leq1+\phi_R(x)\leq C(R-|x|)^p$ in $B_R$. Hence $\phi_R$ is
continuous across $\partial B_R$. By \textbf{Lemma~\ref{lem:2-2}}(i),
we must have $\phi_R\equiv-1$. Since $W_R(0,0^-)=1$, by continuity
there exists some $a_R>0$ such that
\begin{align*}
    W_R(0,-\infty)=-1< W_R(0,-a_R)=\alpha<1=W_R(0,0^-).
\end{align*}

We claim that $a_R\to\infty$ as $R\to\infty$. To prove this, we
consider $W_R$ before translation. By monotonicity in $R$, the limit
$w(x,z)=\lim_R W_R(x,z)$ exists. For any $b\in\R^n$, we choose an
integer $k>|b|$. Letting $R\to\infty$ in \eqref{eqn:3-1}, we have
\begin{align*}
    w(x,z)\leq w(x+b,z)\leq w(x,z).
\end{align*}
Hence $w=w(z)$. Applying the same argument to $W_R$ on
$\R^n\times(-\infty,0)$ and using \eqref{eqn:2-6}, we obtain
\begin{align*}
    L_{1,s}w-cw'+f(w)=0,\quad w'\geq0\quad(z<0),\qquad w=1\quad(z\geq0).
\end{align*}
Moreover, $w$ is continuous at $z=0$, since
\begin{align*}
    0\leq1-w(z)\leq1-W_1(0,z)\leq C(-z)^p\qquad(z<0).
\end{align*}
Applying \textbf{Lemma~\ref{lem:2-2}}(ii) with $k=c$ and $b=0$, we obtain
$w\equiv1$. In particular, for any fixed $T>0$ and all sufficiently
large $R$, we have
\begin{align*}
    W_R(0,-T)>\alpha=W_R(0,-a_R).
\end{align*}
Since $W_R$ is nondecreasing in $z$, we have $-T>-a_R$, that is,
$a_R>T$. This proves the claim.

The translated solution is defined by $U_R(x,z)=W_R(x,z-a_R)$.
Since $a_R\to\infty$, every compact subset of $\R^{n+1}$ lies
in $B_R\times(-\infty,a_R)$ for all sufficiently large $R$.
By \textbf{Lemma~\ref{lem:A-1}}, there exists a subsequence such that
\begin{align*}
    U_R\longrightarrow U\quad\textnormal{in }C^2_{\rm loc}(\R^{n+1}),\qquad
    L_{n+1,s}U-cU_z+f(U)=0,\qquad U(0,0)=\alpha .
\end{align*}
By construction, $U$ is radial in $x$, $U_z\geq0$ and $U_r\leq0$ for
$r>0$. If $U$ attained either $1$ or $-1$, the maximum principle would
imply $U\equiv1$ or $U\equiv-1$, contradicting $U(0,0)=\alpha$.
Hence $-1<U<1$.

In order to prove \eqref{eqn:1-4}, we need to rule out constant limits
of translates with values in $(-1,1)$. Let $P=(x_0,z_0)$ and choose
$b,L$ as in \textbf{Corollary~\ref{cor:2-1}}. For $R>|x_0|+L$, we have
$\overline B_L^n(x_0)\subset B_R$, and $U_R$ is continuous across
$z=a_R$ for $x\in\overline B_L^n(x_0)$. If
$\min_{\overline B_L(P)}U>\alpha_-$, then along the above subsequence
we have, for all sufficiently large $R$,
\begin{align*}
    \min_{\overline B_L(P)}U_R
    \geq\min_{\overline B_L(P)}U-\|U_R-U\|_{L^\infty(B_L(P))}>\alpha_- .
\end{align*}
By \eqref{eqn:2-17} with $z_{\rm top}=a_R$, we have $U_R(P)\geq b(0)$.
Letting $R\to\infty$, we obtain $U(P)\geq b(0)$. Since $P$ is arbitrary,
\textbf{Corollary~\ref{cor:2-1}} implies that any constant obtained by successive
limits of translates of $U$ must be either $1$ or $-1$.

Since $U$ is nondecreasing in $z$, the limits
$\phi^\pm(x)=\lim_{t\to\pm\infty}U(x,t)$ exist.
For every fixed $x,z$, we have $U(x,z+t)\to\phi^\pm(x)$. By
\textbf{Lemma~\ref{lem:A-1}} and \eqref{eqn:2-6}, we obtain
\begin{align*}
    U(\cdot,\cdot+t)\longrightarrow\phi^\pm
    \quad\textnormal{in }C^2_{\rm loc}(\R^{n+1}),\qquad
    L_{n,s}\phi^\pm+f(\phi^\pm)=0\quad\textnormal{on }\R^n .
\end{align*}
Both $\phi^+$ and $\phi^-$ are radial and nonincreasing in $r$.
Hence $\ell_\pm=\lim_{r\to\infty}\phi^\pm(r)$ exist.
For $|X|\leq A<r$, by the triangle inequality we have
\begin{align*}
    \phi^\pm(r+A)\leq\phi^\pm(|re_1+X|)\leq\phi^\pm(r-A).
\end{align*}
It follows that $\phi^\pm(|re_1+X|)\to\ell_\pm$ locally uniformly
in $X$. By \textbf{Lemma~\ref{lem:A-1}} applied to these translates,
$f(\ell_\pm)=0$. Since the two successive limits preserve
\eqref{eqn:2-17}, we have $\ell_\pm\in\{-1,1\}$.
If $\ell_\pm=1$, then $1\geq\phi^\pm(r)\geq1$ by monotonicity.
If $\ell_\pm=-1$, then $\phi^\pm\equiv-1$ by \textbf{Lemma~\ref{lem:2-2}}(i).
Since $\alpha\in(-1,1)$, we conclude that
\begin{align*}
    \phi^-(0)\leq U(0,0)=\alpha\leq\phi^+(0)
    \quad\Longrightarrow\quad \phi^-\equiv-1,\qquad \phi^+\equiv1.
\end{align*}

It remains to determine the limit as $r\to\infty$. By monotonicity
in $r$, the function $\ell$ is well defined by
$\ell(z)=\lim_{r\to\infty}U(r,z)$. For $|X|\leq A<r$, we have
\begin{align*}
    U(r+A,z)\leq U(|re_1+X|,z)\leq U(r-A,z).
\end{align*}
Since both sides tend to $\ell(z)$ for each fixed $z$, every locally
convergent subsequence of these translates has the same limit $\ell(z)$,
independent of $X$. By \textbf{Lemma~\ref{lem:A-1}} the convergence is locally
uniform in $z$, and $\ell$ solves \eqref{eqn:1-2}. Since
$\ell$ is nondecreasing, by \textbf{Corollary~\ref{cor:2-1}} with
$e=e_z$, we have $\ell\equiv\pm1$. The inequality
$\ell(0)\leq U(0,0)=\alpha<1$ implies $\ell\equiv-1$.
This proves \eqref{eqn:1-4}.

We now show that both inequalities for the derivatives of $U$
are strict. To justify differentiation of \eqref{eqn:1-2}, we choose
$\max\{0,\beta-1\}<\eta<\min\{\beta,1\}$. By \textbf{Lemma~\ref{lem:A-1}},
each first derivative $v$ of $U$ is bounded in $C^{1,\eta}$.
For $|Y|\leq1$ we have
\begin{align*}
    \Delta_Y^2 v(P)
    &=\int_0^1[\nabla v(P+tY)-\nabla v(P-tY)]\cdot Y\dd t,\\
    |\Delta_Y^2 v(P)|
    &\leq[\nabla v]_\eta |Y|^{1+\eta}\int_0^1(2t)^\eta\dd t .
\end{align*}
Since $\int_0^1 r^{\eta-\beta}\dd r<\infty$ and $v$ is bounded,
we can differentiate the symmetric integral by the dominated
convergence theorem. Hence each first derivative and its negative
satisfy the equation
\begin{align*}
    L_{n+1,s}v-cv_z+f'(U)v=0
    \quad\textnormal{pointwise on }\R^{n+1}.
\end{align*}
We argue by contradiction. For $v=U_z\geq0$, by \eqref{eqn:1-4}
we have $\int_\R v(x,z)\dd z=2$. If $v(P)=0$ at some point $P$,
then $\nabla v(P)=0$ and
\begin{align*}
    0=L_{n+1,s}v(P)=-C_{n+1,s}
    \int_{\R^{n+1}}\frac{v(Y)}{|P-Y|^{n+1+\beta}}\dd Y<0.
\end{align*}
This contradiction proves that $U_z>0$.

For $v=-U_{x_1}$, we have $v=-(x_1/r)U_r\geq0$ on $\{x_1>0\}$
by radial symmetry. Moreover, $v(Y^*)=-v(Y)$, where
$Y^*=Y-2Y_1e_1$ is the reflection of $Y$ across $\{x_1=0\}$.
Since $\ell\equiv-1$, we have
\begin{align*}
    \int_0^\infty v(re_1,z)\dd r=U(0,z)-\ell(z)=U(0,z)+1>0 .
\end{align*}
If $v(P)=0$ for some $P$ with $P_1>0$, then again $\nabla v(P)=0$.
By splitting the integral into two half-spaces and using the oddness
of $v$ in $x_1$, we obtain
\begin{align*}
    0=L_{n+1,s}v(P)
    &= -C_{n+1,s}\int_{Y_1>0}
    \left(\frac{v(Y)}{|P-Y|^{n+1+\beta}}+
    \frac{v(Y^*)}{|P-Y^*|^{n+1+\beta}}\right)\dd Y\\
    &= C_{n+1,s}\int_{Y_1>0}v(Y)
    \left(\frac1{|P-Y^*|^{n+1+\beta}}-
    \frac1{|P-Y|^{n+1+\beta}}\right)\dd Y<0 .
\end{align*}
Here the strict inequality follows from
$|P-Y^*|^2-|P-Y|^2=4P_1Y_1>0$ for $Y_1>0$ and the fact that
$v$ is positive somewhere in this half-space. Hence
$-U_r(r,z)=v(re_1,z)>0$ for all $r>0$, which proves \eqref{eqn:1-3}.

Let $\theta\in(-1,1)$. Since $U_z>0$, by \eqref{eqn:1-4} there exists
a unique $H_\theta(r)$ such that $U(re_1,H_\theta(r))=\theta$ for
each $r\in\R$. By the implicit function theorem and the evenness
of $U(re_1,z)$ in $r$, we have $H_\theta\in C^2(\R)$,
$H_\theta(-r)=H_\theta(r)$ and $H_\theta'(0)=0$.
Differentiating the above identity with respect to $r$ for $r>0$ yields
\begin{align*}
    0=U_r(r,H_\theta(r))+U_z(r,H_\theta(r))H_\theta'(r),
    \qquad H_\theta'(r)=-\frac{U_r}{U_z}>0 .
\end{align*}
For any fixed $Z$, we have $U(r,Z)\to-1<\theta$ as $r\to\infty$.
Hence $U(r,Z)<U(r,H_\theta(r))$ for all sufficiently large $r$.
By the strict monotonicity in $z$, we have $H_\theta(r)>Z$.
Since $Z$ is arbitrary, we conclude that $H_\theta(r)\to\infty$.
\end{proof}

\section{Asymptotic behavior near a level surface}\label{sec:4}

In this section we study the limiting behavior of $U$ near the
level $U=\alpha$ as $z\to\infty$. Here $U$ is any solution satisfying
the hypotheses of \textbf{Theorems~\ref{thm:1-2}--\ref{thm:1-5}}.
We will show that the profile near this level approaches the
one-dimensional solution $q$ and that $R'(z)\to0$.

Since $U(x,z)\to1$ locally uniformly in $x$ as $z\to\infty$, we
can apply \eqref{eqn:2-17} with $z_{\rm top}=+\infty$.
By \textbf{Lemma~\ref{lem:A-1}}, every locally uniform limit of
translates is again a solution of \eqref{eqn:1-2}. Indeed, a subsequence
converges locally in $C^2$ to the same limit. If a limit depends
only on $(x_1,z)$, we regard it as a function on $\R^{n+1}$ constant
in the other variables. A translation by $(\xi,\tau)$ in these two
variables is a translation by $(\xi e_1,\tau)$ in $\R^{n+1}$.
Hence \eqref{eqn:2-17} applies at every stage. By
\textbf{Corollary~\ref{cor:2-1}}, every constant obtained in this way
is either $1$ or $-1$.

\subsection{Comparison of two directional derivatives}

\begin{lemma}\label{lem:4-1}
Let $u$ be a limit of translates of $U$ which depends only on
$(\xi,z)=(x_1,z)$. Suppose that
\begin{align*}
    u_\xi\leq0,\qquad u_z\geq0,\qquad u(0,0)=\alpha .
\end{align*}
Then $u(\xi,z)=q(-\xi)$.
\end{lemma}

\begin{proof}
Since $u$ depends only on $\xi$ and $z$, by \eqref{eqn:2-6} we have
$L_{2,s}u-cu_z+f(u)=0$. Let's define
\begin{align*}
    p=-u_\xi,\qquad v=u_z,\qquad \mathcal C=\{\alpha_-\leq u\leq\alpha\}.
\end{align*}
We shall compare $p$ with $p+v$ on $\mathcal C$ and extend the
comparison to the whole plane by \eqref{eqn:2-7}.

By \textbf{Lemma~\ref{lem:A-1}}, the solution $u$ and all its translates
have a common $C^{2,\eta}$ bound for $\max(0,\beta-1)<\eta<\min(\beta,1)$.
Since the radial integral $\int_0^1 t^{\eta-\beta}\dd t$ is finite,
we can differentiate \eqref{eqn:2-2} as in the proof of
\textbf{Theorem~\ref{thm:1-1}}. By linearity, we have
\begin{align*}
    \mathcal L_u w:=L_{2,s}w-cw_z+f'(u)w=0
    \qquad (w=p\ \textnormal{or}\ v).
\end{align*}
If $w$ is a linear combination of $p$ and $v$ with $w\geq0$ in $\R^2$
and $w(P)=0$ for some
$P\in\R^2$, then $w_z(P)=0$ and $L_{2,s}w(P)=0$.
By \eqref{eqn:2-3}, we must have $w\equiv0$. The same argument
applies to the linear equation for any limit of translates of $u$.

Since $p,v\geq0$, if $p+v$ vanished anywhere, the minimum principle
would imply $p+v\equiv0$. Then $u\equiv\alpha$, which contradicts
$f(\alpha)<0$ in \eqref{eqn:2-8}. Hence $p+v>0$. Since
$(0,0)\in\mathcal C$, let's define
\begin{align*}
    \mu=\inf_{\mathcal C}\frac{p}{p+v}\in[0,1],\qquad
    D=p-\mu(p+v)=(1-\mu)p-\mu v .
\end{align*}
We have $\mathcal L_u D=0$ in $\R^2$ and $D\geq0$ on $\mathcal C$.

If $m=\inf_{\R^2}D<0$, we choose $P_j\notin\mathcal C$ such that
$D(P_j)\to m$. By \textbf{Lemma~\ref{lem:A-1}}, along a subsequence
$u(P_j+\cdot)\to u_*$ in $C^2_{\rm loc}$. Hence
\begin{align*}
    D(P_j+\cdot)&\longrightarrow D_*:=-(1-\mu)(u_*)_\xi-\mu(u_*)_z,
    &\mathcal L_{u_*}D_*&=0,\\
    D_*(0)&=m\leq D_*(P)\quad(P\in\R^2),
    &u_*(0)&\in[-1,\alpha_-]\cup[\alpha,1].
\end{align*}
At the minimum, $(D_*)_z(0)=0$ and $L_{2,s}D_*(0)\leq0$.
By \eqref{eqn:2-7}, we have
\begin{align*}
    0=\mathcal L_{u_*}D_*(0)\leq f'(u_*(0))m\leq2\lambda_0m<0 .
\end{align*}
This contradiction proves $D\geq0$ in $\R^2$.

Suppose that $\mu<1$. We now choose $P_j\in\mathcal C$ such that
$p(P_j)/(p+v)(P_j)\to\mu$. Since $p+v$ is bounded, we have
\begin{align*}
    0\leq D(P_j)=(p+v)(P_j)
    \left(\frac{p(P_j)}{(p+v)(P_j)}-\mu\right)\longrightarrow0 .
\end{align*}
As above, along a subsequence $u(P_j+\cdot)\to u_*$ locally in $C^2$.
This time $u_*(0)\in[\alpha_-,\alpha]$, $D_*\geq0$ and $D_*(0)=0$.
By the strong minimum principle, $D_*\equiv0$.

For $N=\sqrt{(1-\mu)^2+\mu^2}$, let's define the orthogonal coordinates
\begin{align*}
    \tau=\frac{(1-\mu)z-\mu\xi}{N},\qquad
    \sigma=\frac{(1-\mu)\xi+\mu z}{N}.
\end{align*}
Since $\partial_\sigma u_*=-D_*/N=0$, we have $u_*=\varphi(\tau)$.
In $\R^{n+1}$ the direction $e$ and the derivative in $z$ satisfy
\begin{align*}
    e=\frac{-\mu e_1+(1-\mu)e_z}{N},\qquad
    e\cdot e_z=\frac{1-\mu}{N}>0,\qquad
    (u_*)_z=\frac{1-\mu}{N}\varphi'(\tau)\geq0 .
\end{align*}
Hence $\varphi$ is nondecreasing, including the case $\mu=0$.
By \textbf{Corollary~\ref{cor:2-1}}, $u_*$ is constant and equals
$1$ or $-1$, contrary to $u_*(0)\in[\alpha_-,\alpha]$.

Hence $\mu=1$ and $0\leq D=-v\leq0$. Writing $u=\widetilde q(-\xi)$,
we have
\begin{align*}
    L_{1,s}\widetilde q+f(\widetilde q)=0,\qquad
    \widetilde q'(-\xi)=p(\xi,z)>0,\qquad \widetilde q(0)=\alpha ,
\end{align*}
where strict positivity follows from $p+v>0$. By
\textbf{Corollary~\ref{cor:2-1}} with $e=-e_1$, both limits of
$\widetilde q$ belong to $\{-1,1\}$.
Since $\widetilde q$ is increasing and $-1<\alpha<1$, we have
$\widetilde q(\pm\infty)=\pm1$. By \textbf{Lemma~\ref{lem:2-1}}
and $\widetilde q(0)=q(0)=\alpha$, we conclude that $\widetilde q=q$.
\end{proof}

\subsection{Convergence to the one-dimensional solution}

We apply \textbf{Lemma~\ref{lem:4-1}} to translates of $U$ about points
on the level $U=\alpha$. The following lemma also determines the
limiting distance between any two fixed levels along a ray.

\begin{lemma}\label{lem:4-2}
Assume \eqref{asm:1-1}, $n\geq1$, $0<s<1$ and $c>0$. Let
$U=U(r,z)$ be a bounded classical solution of \eqref{eqn:1-2}
satisfying
\begin{align*}
    -1<U<1,\qquad U_z>0,\qquad U_r<0\quad(r>0),
\end{align*}
and \eqref{eqn:1-4}, with all three limits locally uniform in the
remaining variables. For all sufficiently large $z$, the radius $R(z)$
is defined by $U(R(z),z)=\alpha$. As $z\to\infty$, we have
\begin{align*}
    R\longrightarrow\infty,\qquad R'>0,\qquad R'\to0,\qquad R=o(z).
\end{align*}
Moreover, if $q(0)=\alpha$, then
\begin{align}\label{eqn:4-1}
    U(R(z)+\xi,z+\tau)\longrightarrow q(-\xi)
    \quad\textnormal{locally in }C^2(\R^2).
\end{align}
Equivalently, in Cartesian coordinates the translates
$U(|R(z)e_1+X|,z+T)$ converge locally in $C^2(\R^{n+1})$ to $q(-X_1)$.
For every $\theta\in(-1,1)$, we also have
\begin{align}\label{eqn:4-2}
    R_\theta(z)-R(z)\longrightarrow-q^{-1}(\theta).
\end{align}
In particular, if $z_j\to\infty$ and $r_j\geq0$, then
\begin{align*}
    r_j-R(z_j)\to-\infty &\quad\Longrightarrow\quad U(r_j,z_j)\to1,\\
    r_j-R(z_j)\to+\infty &\quad\Longrightarrow\quad U(r_j,z_j)\to-1 .
\end{align*}
\end{lemma}

\begin{proof}
Fix $\theta\in(-1,1)$. By \eqref{eqn:1-4} and $U_z>0$, the
height $H_\theta(r)$ exists and is unique for every $r\geq0$.
For $z>H_\theta(0)$, we have
\begin{align*}
    U(0,z)>\theta>\lim_{r\to\infty}U(r,z)=-1 .
\end{align*}
Since $U_r<0$ for $r>0$, there is exactly one $R_\theta(z)>0$
such that $U(R_\theta(z),z)=\theta$. For every $M>0$,
\begin{align*}
    U(M,z)\to1>\theta\quad\Longrightarrow\quad
    R_\theta(z)>M\quad\textnormal{for all sufficiently large }z .
\end{align*}
Hence $R_\theta(z)\to\infty$. Its increasing inverse $H_\theta$
also tends to infinity. In particular, $R=R_\alpha\to\infty$. Differentiating
$U(R(z),z)=\alpha$ with respect to $z$, we have
\begin{align*}
    U_r(R(z),z)R'(z)+U_z(R(z),z)=0,\qquad
    R'(z)=-U_z(R(z),z)/U_r(R(z),z)>0 .
\end{align*}

To prove \eqref{eqn:4-1}, let $z_j\to\infty$ be any sequence and
$R_j=R(z_j)$. By \textbf{Lemma~\ref{lem:A-1}}, there exists a subsequence
such that
\begin{align*}
    U_j(X,t)=U(|R_je_1+X|,z_j+t)\longrightarrow\Psi(X,t)
    \quad\textnormal{in }C^2_{\rm loc}.
\end{align*}
For fixed $M>0$ and $|X|\leq M<R_j$, we have $|R_je_1+X|\geq R_j-M>0$.
By the chain rule, with the derivatives of $U$ evaluated at
$(|R_je_1+X|,z_j+t)$, we obtain
\begin{align*}
    \partial_{X_1}U_j&=U_r\frac{R_j+X_1}{|R_je_1+X|}\leq0,
    \qquad \partial_tU_j=U_z>0,\\
    |\partial_{X_i}U_j|&=|U_r|\frac{|X_i|}{|R_je_1+X|}
    \leq\|\nabla U\|_\infty\frac{M}{R_j-M}\to0
    \qquad(2\leq i\leq n).
\end{align*}
Since $M$ is arbitrary, $\Psi$ depends only on $X_1$ and $t$.
By \textbf{Lemma~\ref{lem:A-1}} and \eqref{eqn:2-6}, we have
\begin{align*}
    L_{2,s}\Psi-c\Psi_t+f(\Psi)=0,\qquad
    \Psi(0,0)=\alpha,\qquad \Psi_{X_1}\leq0,\quad \Psi_t\geq0 .
\end{align*}
By \textbf{Lemma~\ref{lem:4-1}}, we must have $\Psi=q(-X_1)$.
Since the limit is independent of the subsequence, this proves
\eqref{eqn:4-1}. In particular,
\begin{align*}
    R'(z)=-\frac{U_z(R(z),z)}{U_r(R(z),z)}\to0
    \quad\textnormal{since }U_z\to0,\ U_r\longrightarrow-q'(0)<0\ \textnormal{on }r=R(z).
\end{align*}
For any $\eps>0$, we choose $Z>0$ such that $R'(t)<\eps$ for
all $t\geq Z$. Integrating this inequality from $Z$ to $z$ yields
\begin{align*}
    0\leq\frac{R(z)}z=\frac{R(Z)}z+\frac1z\int_Z^z R'(t)\dd t
    \leq\frac{R(Z)}z+\eps,\qquad z\geq Z.
\end{align*}
Since $\eps>0$ is arbitrary, letting $z\to\infty$ yields $R=o(z)$.

To prove \eqref{eqn:4-2}, let's define $a_\theta=-q^{-1}(\theta)$
for $\theta\in(-1,1)$. Since $q$ is strictly increasing, we have
$q(-a_\theta+\eps)>\theta>q(-a_\theta-\eps)$ for any $\eps>0$.
By \eqref{eqn:4-1} and the strict monotonicity of $U$ in $r$, we have
\begin{align*}
    U(R(z)+a_\theta-\eps,z)&>\theta>U(R(z)+a_\theta+\eps,z),\\
    R(z)+a_\theta-\eps&<R_\theta(z)<R(z)+a_\theta+\eps
\end{align*}
for all sufficiently large $z$. This proves \eqref{eqn:4-2}.
For any fixed $\theta\in(-1,1)$ it follows that
\begin{align*}
    r_j-R_\theta(z_j)=r_j-R(z_j)+q^{-1}(\theta)+o(1).
\end{align*}
If the right-hand side tends to $-\infty$, then $U(r_j,z_j)>\theta$
for all large $j$. If it tends to $+\infty$, then $U(r_j,z_j)<\theta$
for all large $j$. Since $\theta$ is arbitrary and $|U|<1$, both
limits follow.
\end{proof}

\subsection{Estimates away from the level surface}

We estimate $1-U$ and $1+U$ on the two sides of $r=R(z)$.
The size of the neighborhood on which we can use \eqref{eqn:2-8}
is determined by \textbf{Lemma~\ref{lem:4-2}}.

\begin{lemma}\label{lem:4-3}
For all sufficiently large $z$, with $R=R(z)$, we have
\begin{align}\label{eqn:4-3}
    \sup_{0\leq r\leq 3R/4}(1-U(r,z))
    +\sup_{r\geq 3R/2}(1+U(r,z))\leq C R^{-\beta}.
\end{align}
Moreover, $|\nabla U|^2\leq C(1-|U|)$ in $\R^{n+1}$.
\end{lemma}

\begin{proof}
Let $P=(x,z)$ and $D=R/16$. We claim that if $|x|\leq3R/4$,
then $U\geq\alpha$ in $B_D(P)$, and if $|x|\geq3R/2$, then
$U\leq\alpha_-$ in $B_D(P)$, provided $z$ is sufficiently large.
Indeed, by $R=o(z)$, $R'\to0$ and \eqref{eqn:4-2}, we have
\begin{align*}
    \sup_{|t-z|\leq D}\bigl(|R(t)-R|+|R_{\alpha_-}(t)-R|\bigr)=o(R).
\end{align*}
In fact, since $z-D\to\infty$, by the mean value theorem the
first difference is bounded by $D\sup_{|t-z|\leq D}|R'(t)|=o(R)$.
By \eqref{eqn:4-2}, the second difference is bounded by the first
plus $O(1)$. Hence for $(x',t)\in B_D(P)$ and $z$ sufficiently large,
\begin{align*}
    |x|\leq 3R/4&\ \Longrightarrow\ |x'|\leq 13R/16<R(t),\\
    |x|\geq 3R/2&\ \Longrightarrow\ |x'|\geq 23R/16>R_{\alpha_-}(t).
\end{align*}
The claim follows from the monotonicity of $U$ in $r$.

Let's define $\mathcal L=L_{n+1,s}-c\partial_z+\lambda_0$.
By \eqref{eqn:1-2} and \eqref{eqn:2-8}, we have
\begin{align*}
    \mathcal L(1-U)&= f(U)+\lambda_0(1-U)
    \leq-\lambda_0(1-U) &&(U\geq\alpha),\\
    \mathcal L(1+U)&=-f(U)+\lambda_0(1+U)
    \leq-\lambda_0(1+U) &&(U\leq\alpha_-).
\end{align*}
We write $w=1-U$ in the first case and $w=1+U$ in the second one.
In either case, $0\leq w\leq2$ in $\R^{n+1}$ and $\mathcal Lw\leq0$
in $B_D(P)$.

To estimate $w(P)$, we choose a smooth function $0\leq\zeta\leq1$
which vanishes near the origin and equals one outside $B_1$.
Let's define $\chi=\zeta^2$ and $\chi_D(X)=\chi((X-P)/D)$.
Making the change of variables $H=D Y$ in \eqref{eqn:2-2} and
applying the chain rule, we obtain
\begin{align*}
    L_{n+1,s}\chi_D(X)&=D^{-\beta}(L_{n+1,s}\chi)((X-P)/D),\\
    |\nabla\chi_D(X)|&\leq2D^{-1}\|\nabla\zeta\|_\infty\sqrt{\chi_D(X)}.
\end{align*}
Since $\lambda_0 u^2-Cu/D\geq-C^2/(4\lambda_0 D^2)$ for all $u$,
taking $u=\sqrt{\chi_D}$ yields, for $D\geq1$,
\begin{align*}
    \mathcal L\chi_D
    \geq -CD^{-\beta}-CD^{-1}\sqrt{\chi_D}+\lambda_0\chi_D
    \geq -CD^{-\beta}-\frac{C^2}{4\lambda_0 D^2}
    \geq -C_1D^{-\beta}.
\end{align*}
Here we used $\beta<2$ in the last inequality. We choose $A>0$
such that $A\lambda_0\geq2C_1$. For the comparison function $B$
defined by $B=2\chi_D+AD^{-\beta}$, we have
\begin{align*}
    B\geq2\geq w\quad\textnormal{on }B_D(P)^c,\qquad
    \mathcal L(B-w)\geq(A\lambda_0-2C_1)D^{-\beta}\geq0\quad\textnormal{in }B_D(P).
\end{align*}
If $B-w$ attained a negative minimum in $B_D(P)$, then at the
minimum point we would have $L_{n+1,s}(B-w)\leq0$,
$\partial_z(B-w)=0$ and $\lambda_0(B-w)<0$, which contradicts
the second inequality. Hence $w(P)\leq B(P)=AD^{-\beta}=16^\beta AR^{-\beta}$.
This proves \eqref{eqn:4-3}.

For each unit vector $e$ and each $P\in\R^{n+1}$, we apply
Glaeser's inequality~\cite[Eq.~(1.1)]{GG} to $v(t)=1\pm U(P+te)$.
By \textbf{Lemma~\ref{lem:A-1}}, $v$ is nonnegative and of class $C^2$ with
$\|v''\|_\infty\leq M:=\sup_X\|D^2U(X)\|_{\rm op}<\infty$. Hence
\begin{align*}
    |e\cdot\nabla U(P)|^2=|v'(0)|^2
    \leq 2v(0)\|v''\|_\infty\leq 2M(1\pm U(P)).
\end{align*}
Taking the supremum over $e$ and the smaller of the two bounds,
we obtain $|\nabla U(P)|^2\leq2M(1-|U(P)|)$.
\end{proof}

\section{An integral identity and estimates for the level radius}\label{sec:5}

We reduce \eqref{eqn:1-14} to an estimate for $\mathcal D$ in
\eqref{eqn:5-2}. Let $U$ be as in \textbf{Section~\ref{sec:4}} and
$V=P_y^{(n+1)}*U$. We recall that $\beta=2s$, $a=1-\beta$ and
$R=R_\alpha$. By \textbf{Lemma~\ref{lem:4-2}} and \textbf{Lemma~\ref{lem:4-3}}, we can choose $Z>e$ so large
that $R(z)>e$, $0<R'(z)\leq1$ and \eqref{eqn:4-3} holds for all
$z\geq Z$. Let's define
\begin{align*}
    h(z)=\lambda R(z),\qquad
    \lambda=\begin{cases}0,&n=1,\\ 1/2,&n\geq2,\end{cases}
    \qquad B_h(z)=\int_{h(z)}^\infty U_z(-U_r)\dd r .
\end{align*}
When $n\geq2$, we choose $h(z)=R(z)/2$ so that $1/r\leq2/R(z)$
for all $r\geq h(z)$. When $n=1$, the term involving $1/r$ in the
equation for $V$ vanishes. In this case we integrate from $r=0$
and will see that the value of the boundary term at $r=0$ determines
the growth of $R(z)$.

Since $V$ is radially symmetric with respect to $x$, for $r>0$ we have
\begin{align}\label{eqn:5-1}
    y^a V_{rr}+\frac{n-1}{r}y^a V_r+y^a V_{zz}
    +\partial_y(y^a V_y)=0 .
\end{align}
Indeed, since $\partial_{x_i}V=V_r x_i/r$, we obtain
\begin{align*}
    \sum_{i=1}^n\partial_{x_i x_i}V
    =V_{rr}\sum_{i=1}^n\frac{x_i^2}{r^2}
    +V_r\sum_{i=1}^n\left(\frac1r-\frac{x_i^2}{r^3}\right)
    =V_{rr}+\frac{n-1}{r}V_r .
\end{align*}
In order to integrate equation \eqref{eqn:5-1} after multiplying it
by $V_r$, let's define
\begin{align*}
    T(r,z)&=\frac{d_s}{2}\int_0^\infty y^a(V_r^2-V_z^2-V_y^2)\dd y-F(U(r,z)),\\
    P(r,z)&=d_s\int_0^\infty y^aV_rV_z\dd y,\qquad
    A(r,z)=d_s\int_0^\infty y^aV_r^2\dd y .
\end{align*}
For $n\geq2$, the function $I_h$ is defined by
$I_h(z)=\int_{h(z)}^\infty A(r,z)\dd r/r$. For $n=1$, we take
$I_h=0$. The function $\mathcal D$ that we will estimate in
\textbf{Section~\ref{sec:6}} is defined by
\begin{align}\label{eqn:5-2}
    \mathcal D(z)=(n-1)I_h(z)-T(h(z),z)+h'(z)P(h(z),z).
\end{align}

\subsection{Integration of the equation for the extension}

\begin{lemma}\label{lem:5-1}
For any $z\geq Z$, we have
\begin{align}\label{eqn:5-3}
    c\int_Z^z B_h(t)\dd t=\int_Z^z\mathcal D(t)\dd t+\mathcal J(z),
    \qquad
    \mathcal J(z)=d_s\int_0^\infty y^a[K_y(z)-K_y(Z)]\dd y ,
\end{align}
where
\begin{align*}
    K_y(z)=\int_{h(z)}^\infty V_rV_z\dd r,\qquad
    |\mathcal J(z)|\leq C
    \begin{cases}
    z^{1-\beta},&\beta<1,\\
    \log z,&\beta=1,\\
    1,&\beta>1 .
    \end{cases}
\end{align*}
\end{lemma}

\begin{proof}
We will integrate in $y$ over a finite interval $(\eps,Y)$ and
let $\eps\downarrow0$ and $Y\to\infty$. To justify these limits we
need some estimates for $V$ and $K_y$. Here $y$ denotes the extension
variable and the subscript in $K_y$ indicates the parameter $y$.

For any $y>0$, by \eqref{eqn:2-12} and \eqref{eqn:2-13}, we have
\begin{align*}
    \|\nabla_{x,z}V\|_\infty\leq C\min\{1,y^{-1}\},\qquad
    \|D_{x,z}^2V\|_\infty\leq C y^{-2}.
\end{align*}
The integrals defining $T$, $P$ and $A$ converge by \eqref{eqn:2-15}
and the inequality $2|V_rV_z|\leq V_r^2+V_z^2$. Since $U_z>0$ and
the Poisson kernel is positive, we have $V_z\geq0$. For each $y>0$,
$P_y^{(n+1)}$ and $U+1$ are nonnegative and radially nonincreasing
in $x$. As in the proof of \textbf{Lemma~\ref{lem:3-1}}, we apply
\cite[Lemma~A.2]{FQT} on each slice to $P_y^{(n+1)}(\cdot,z-t)$
and $(U(\cdot,t)+1)\mathbf1_{B_\ell^n}$. After integration in $t$
and monotone convergence as $\ell\to\infty$, we obtain
$V_r=\partial_r[P_y^{(n+1)}*(U+1)]\leq0$.

For any fixed $z$ and $y>0$, by \eqref{eqn:1-4} and the dominated
convergence theorem, we obtain
\begin{align*}
    \lim_{r\longrightarrow\infty}V(r,z,y)
    =\int_{\R^{n+1}}P_y^{(n+1)}(H)
    \lim_{r\longrightarrow\infty}U((re_1,z)-H)\dd H=-1,
\end{align*}
where we have written $U$ in Cartesian coordinates. Since $V_r\leq0$,
for any $b\geq0$ we have
\begin{equation}\label{eqn:5-4}
    \begin{aligned}
    \int_b^\infty |V_r(r,z,y)|\dd r&=V(b,z,y)+1\leq2,\\
    \int_b^\infty V_r^2\dd r
    &\leq\|V_r\|_\infty\int_b^\infty|V_r|\dd r
    \leq C\min(1,y^{-1}).
    \end{aligned}
\end{equation}
Similarly, $\int_b^\infty(-U_r)\dd r=U(b,z)+1$, which implies that
$0\leq B_h\leq2\|U_z\|_\infty$.

When $n\geq2$, we also need to estimate $I_h$. For fixed $z$, $D_z(y)$ is defined by the integral below.
Since $R/r\leq2$ for $r\geq R/2$, by
\eqref{eqn:5-4} we have
\begin{align*}
    D_z(y):=R\int_{R/2}^\infty V_r^2\frac{\dd r}{r}
    \leq 2\int_{R/2}^\infty V_r^2\dd r\leq C\min(1,y^{-1}).
\end{align*}
On the other hand, since $V_r(0,z,y)=0$, by the estimate for the
second derivatives of $V$ we obtain
\begin{align*}
    \frac{|V_r(r,z,y)|}{r}
    \leq\frac1r\int_0^r|V_{rr}(u,z,y)|\dd u\leq Cy^{-2},
    \qquad
    D_z(y)\leq CRy^{-2}\int_{R/2}^\infty |V_r|\dd r\leq CRy^{-2}.
\end{align*}
Combining the above two estimates and applying Tonelli's theorem, we have
\begin{align}\label{eqn:5-5}
    D_z(y)\leq C\min\{1,y^{-1},Ry^{-2}\},\qquad
    RI_h=d_s\int_0^\infty y^aD_z(y)\dd y .
\end{align}
In particular, for each fixed $R$ the integral is bounded by
$C\int_0^1 y^{1-\beta}\dd y+CR\int_1^\infty y^{-1-\beta}\dd y$.

We claim that $\mathcal J(z)$ satisfies the estimate in the lemma.
By \eqref{eqn:5-4}, we have
\begin{align*}
    |K_y(z)|\leq\|V_z\|_\infty\int_h^\infty|V_r|\dd r
    \leq C\min(1,y^{-1}).
\end{align*}
If $\beta\leq1$, then $y^{-\beta}$ is not integrable on $(1,\infty)$.
Hence the estimate $y^a|K_y(z)|\leq Cy^{-\beta}$ alone does not
suffice. We estimate $K_y(z)-K_y(Z)$ before integrating with respect
to $y$.

For $Z\leq t\leq z$ and $L>h(z)$, let's define
$K_{y,L}(t)=\int_{h(t)}^L V_r(r,t,y)V_z(r,t,y)\dd r$. Since
\begin{align*}
    \partial_z(V_rV_z)
    =V_{rz}V_z+V_rV_{zz}
    =\partial_r\!\left(\tfrac12 V_z^2\right)+V_rV_{zz},
\end{align*}
by differentiating $K_{y,L}$ with respect to $t$, we obtain
\begin{align*}
    K_{y,L}'(t)
    &=\int_{h(t)}^L\partial_z(V_rV_z)(r,t,y)\dd r
    -h'(t)(V_rV_z)(h(t),t,y)\\
    &=\left[\tfrac12 V_z(r,t,y)^2\right]_{r=h(t)}^{r=L}
    +\int_{h(t)}^L V_r V_{zz}\dd r
    -h'(t)(V_rV_z)(h(t),t,y).
\end{align*}
Since $|h'(t)|\leq1$ and $\int_{h(t)}^L|V_r|\dd r\leq2$, for
$y\geq1$ we have
\begin{align*}
    |K_{y,L}'(t)|
    \leq \|V_z\|_\infty^2+2\|V_{zz}\|_\infty
    +|h'(t)|\,\|V_r\|_\infty\|V_z\|_\infty
    \leq Cy^{-2}.
\end{align*}
Integrating from $Z$ to $z$ and using
$|K_{y,L}|\leq 2\|V_z\|_\infty$, we obtain
\begin{align*}
    y^a|K_{y,L}(z)-K_{y,L}(Z)|\leq C
    \begin{cases}
    y^{1-\beta},&0<y<1,\\
    \min\{y^{-\beta},(z-Z)y^{-1-\beta}\},&y\geq1 .
    \end{cases}
\end{align*}
This bound is independent of $L$. By \eqref{eqn:5-4}, it holds also
for $K_y=\lim_{L\to\infty}K_{y,L}$.
We use the bound $Cy^{-\beta}$ on $[1,z]$ and the bound
$C(z-Z)y^{-1-\beta}$ on $[z,\infty)$. It follows that
\begin{align*}
    |\mathcal J(z)|
    &\leq C\left[\int_0^1 y^{1-\beta}\dd y+\int_1^z y^{-\beta}\dd y
    +(z-Z)\int_z^\infty y^{-1-\beta}\dd y\right]\\
    &\leq C\left[\frac1{2-\beta}+\int_1^z y^{-\beta}\dd y
    +\frac{z^{1-\beta}}{\beta}\right],\\
    \int_1^z y^{-\beta}\dd y
    &=\begin{cases}
    (z^{1-\beta}-1)/(1-\beta),&\beta\ne1,\\
    \log z,&\beta=1.
    \end{cases}
\end{align*}
This proves our claim for all $0<\beta<2$.

We prove \eqref{eqn:5-3}. For $0<\eps<1<Y$, let
$J=(\eps,Y)$. The functions $T_J,P_J,A_J$ are defined in the same
way as $T,P,A$, except that the integrals in $y$ are taken over $J$.
In particular, $T_J$ still contains the term $-F(U)$. Multiplying
equation \eqref{eqn:5-1} by $V_r$, we notice that
\begin{align*}
    y^aV_rV_{rr}&=\partial_r(\tfrac12 y^aV_r^2),\\
    y^aV_rV_{zz}&=\partial_z(y^a V_rV_z)-\partial_r(\tfrac12 y^a V_z^2),\\
    V_r\partial_y(y^aV_y)&=\partial_y(y^aV_rV_y)
    -\partial_r(\tfrac12 y^a V_y^2).
\end{align*}
Since $\partial_r F(U)=f(U)U_r$, by multiplying the resulting
equation by $d_s$ and integrating from $\eps$ to $Y$, we obtain
\begin{align}\label{eqn:5-6}
    \partial_rT_J+\partial_zP_J
    =-\frac{n-1}{r}A_J-d_s[y^a V_yV_r]_{y=\eps}^{y=Y}-f(U)U_r .
\end{align}

When $n=1$, the first term on the right hand side of \eqref{eqn:5-6}
vanishes. Since $V$ is even in the transverse variable, we have
$V_r(0,t,y)=0$ and can integrate up to $r=0$ by continuity for
$\eps\leq y\leq Y$.

Let $t$ denote the height of integration. For $L>h(z)$ and $Z\leq t\leq z$,
by the fundamental theorem of calculus and Leibniz's rule, we have
\begin{align*}
    \int_{h(t)}^L\partial_rT_J(r,t)\dd r
    &=T_J(L,t)-T_J(h(t),t),\\
    \int_{h(t)}^L\partial_zP_J(r,t)\dd r
    &=\frac{\dd}{\dd t}\int_{h(t)}^L P_J(r,t)\dd r
    +h'(t)P_J(h(t),t).
\end{align*}
The plus sign before $h'P_J$ comes from moving the lower endpoint
term to the other side. In fact $h'P_J\leq0$ since $V_rV_z\leq0$.
Integrating with respect to $t$ from $Z$ to $z$, we obtain
\begin{align*}
    \left[\int_{h(t)}^L P_J(r,t)\dd r\right]_{t=Z}^{t=z}
    =d_s\int_\eps^Y y^a[K_{y,L}(z)-K_{y,L}(Z)]\dd y .
\end{align*}

We keep $L$ fixed while letting $\eps\downarrow0$ and $Y\to\infty$.
Since $U_{x_1}$ is bounded and uniformly continuous,
$V_r(r,t,\eps)\to U_r(r,t)$ uniformly on the $e_1$ axis.
By \eqref{eqn:2-13}, \eqref{eqn:2-14} and \eqref{eqn:1-2}, we have
\begin{align*}
    Y^a |V_yV_r|(r,t,Y)&\leq CY^{-1-\beta}\to0,\\
    d_s\eps^a V_y(r,t,\eps)&\to -L_{n+1,s}U=f(U)-cU_z,\\
    -d_s[y^aV_y V_r]_{y=\eps}^{y=Y}-f(U)U_r
    &\to(f(U)-cU_z)U_r-f(U)U_r=-cU_zU_r .
\end{align*}
All three limits are uniform. The integrals defining $T_J,P_J,A_J$
converge uniformly by \eqref{eqn:2-13} and \eqref{eqn:2-15}.
For the difference of the two endpoint integrals, the bound for
$K_{y,L}(z)-K_{y,L}(Z)$ above is integrable with weight $y^a$.
Hence integration of \eqref{eqn:5-6} yields
\begin{equation}\label{eqn:5-7}
    \begin{aligned}
    &\int_Z^z\left[T(L,t)-T(h(t),t)+h'(t)P(h(t),t)
       +(n-1)\int_{h(t)}^L A(r,t)\frac{\dd r}{r}\right]\dd t\\
    &\quad+d_s\int_0^\infty y^a[K_{y,L}(z)-K_{y,L}(Z)]\dd y
    =c\int_Z^z\int_{h(t)}^L U_z(-U_r)\dd r\dd t .
    \end{aligned}
\end{equation}
We omit the integral involving $A$ when $n=1$.

For fixed $t$ and $y>0$, since $\int\nabla P_y^{(n+1)}=0$,
by \eqref{eqn:1-4} and dominated convergence we have
\begin{align*}
    \nabla V(Le_1,t,y)=\int_{\R^{n+1}}
    \nabla P_y^{(n+1)}(H)[U((Le_1,t)-H)+1]\dd H\longrightarrow0 .
\end{align*}
Here the gradients include the derivative in $y$. By \eqref{eqn:2-13}
we have, independently of $L$ and $t$,
\begin{align*}
    y^a|\nabla V(Le_1,t,y)|^2\leq C
    \begin{cases}
       y^{1-\beta}+y^{\beta-1},&0<y<1,\\
       y^{-1-\beta},&y\geq1 .
    \end{cases}
\end{align*}
Since $F(U(L,t))\to F(-1)=0$, dominated convergence in $y$ and
$t$ yields $\int_Z^z T(L,t)\dd t\to0$. The bound independent of $L$ justifies
dominated convergence for the difference of the endpoint integrals.
The remaining integrals in $r$ increase to their limits, which are
finite by \eqref{eqn:5-4}, \eqref{eqn:5-5} and boundedness of $U_z$.
Letting $L\to\infty$ in \eqref{eqn:5-7} proves \eqref{eqn:5-3}.
\end{proof}

\subsection{Estimates for the drift and the boundary terms}

Let $\mathcal F=\mathcal F_{n,s}$ be as in \eqref{eqn:1-14}. For $z\geq Z$,
the function $S(z)$ is defined by the integral below. We will use the
following lower bound for $\mathcal F$ in estimating $\mathcal J$ and
the integral of $B_h$.
\begin{align*}
    S(z)=\int_Z^z\mathcal F(R(t))\dd t,\qquad
    \mathcal F(R)\geq c_0 R^{-\beta}\quad(R\geq e).
\end{align*}
Indeed, the four possible values of $R^\beta\mathcal F(R)$ are
$\kappa_s$, $(n-1)\sigma_s R^{\beta-1}$ for $\beta>1$,
$2(n-1)\log R/\pi$ for $\beta=1$, and $\kappa_{n,s}$ for
$\beta<1$ in the respective cases of \eqref{eqn:1-14}.
Each expression has a positive lower bound.

By \textbf{Lemma~\ref{lem:4-2}}, we know that $R(z)\to\infty$ and $R(z)=o(z)$.
We do not yet know whether $S(z)\to\infty$. For this reason we compare
the error terms with $R(z)+S(z)$. If $\eta$ is measurable and locally bounded with
$\eta(t)\to0$, then for $Z<T<z$ we have
\begin{align*}
    \int_Z^z|\eta(t)|\mathcal F(R(t))\dd t
    \leq \underbrace{\int_Z^T|\eta(t)|\mathcal F(R(t))\dd t}_{C_T}
    +\sup_{t\geq T}|\eta(t)|\,S(z).
\end{align*}
After division by $R(z)+S(z)$, the upper limit as $z\to\infty$ is
at most $\sup_{t\geq T}|\eta(t)|$. As $T\to\infty$, this bound tends
to zero, which proves
\begin{align}\label{eqn:5-8}
    \int_Z^z|\eta(t)|\mathcal F(R(t))\dd t=o(R(z)+S(z)).
\end{align}

\begin{lemma}\label{lem:5-2}
As $z\to\infty$, we have
\begin{align}\label{eqn:5-9}
    \int_Z^z B_h(t)\dd t=m_s R(z)+o(R(z)+S(z)),\qquad
    \mathcal J(z)=o(R(z)+S(z)).
\end{align}
\end{lemma}
\begin{proof}
To interchange the order of integration in the first integral
of \eqref{eqn:5-9}, we replace $(h(t),\infty)$ by the fixed interval
$(0,L)$, where $L=2R(z)$ for $z>Z$. Since $R$ is
increasing, $L\geq2R(t)$ for all $Z\leq t\leq z$. By
\eqref{eqn:4-3} and the monotonicity of $U$ in $r$, we have, with
$E_t=[0,h(t)]\cup[L,\infty)$,
\begin{align*}
    \left| B_h(t)-\int_0^L U_z(-U_r)\dd r\right|
    &\leq\sup_{r\in E_t}U_z(r,t)\int_{E_t}(-U_r)\dd r,\\
    \int_{E_t}(-U_r)\dd r
    &=U(0,t)-U(h(t),t)+U(L,t)+1\\
    &\leq [1-U(h(t),t)]+[1+U(L,t)]
    \leq CR(t)^{-\beta}.
\end{align*}
The same phase bounds hold throughout $E_t$, since $h(t)\leq R(t)/2$
and $L\geq 2R(t)$. In particular,
$\sup_{r\in E_t}U_z\leq CR(t)^{-\beta/2}$ by \textbf{Lemma~\ref{lem:4-3}}.
The accumulated error is at most
\begin{align*}
    C\int_Z^z R(t)^{-3\beta/2}\dd t
    \leq\frac C{c_0}\int_Z^z R(t)^{-\beta/2}\mathcal F(R(t))\dd t
    =o(R(z)+S(z))
\end{align*}
by \eqref{eqn:5-8}.

For each $r>0$, we change variables from $t$ to $v=U(r,t)$.
By $U_z>0$ and the implicit function theorem, the inverse
$t=H_v(r)$ is continuous in $(r,v)$ and
$\dd v=U_z(r,t)\dd t$ for fixed $r$. By Fubini's theorem, with
$r=R(z)\rho$ in the last integral, we have
\begin{equation}\label{eqn:5-10}
    \begin{aligned}
    &\frac1{R(z)}\int_Z^z\!\int_0^{2R(z)} U_z(-U_r)\dd r\dd t\\
    &\quad=\frac1{R(z)}\int_0^{2R(z)}\!
        \int_{U(r,Z)}^{U(r,z)}-U_r(r,H_v(r))\dd v\dd r\\
    &\quad=\int_0^2\int_{-1}^1
        \mathbf1_{\{U(r,Z)<v<U(r,z)\}}[-U_r(r,H_v(r))]\dd v\dd\rho .
    \end{aligned}
\end{equation}
Fix $0<\rho<2$ and $-1<v<1$. Since $r=R(z)\rho\to\infty$,
we have $t_z=H_v(r)\to\infty$. By \eqref{eqn:4-2} and the local
$C^1$ convergence in \eqref{eqn:4-1},
\begin{align*}
    \xi_z&:=r-R(t_z)=R_v(t_z)-R(t_z)\to-q^{-1}(v),\\
    -U_r(r,t_z)&=-U_r(R(t_z)+\xi_z,t_z)\to q'(q^{-1}(v)).
\end{align*}
On the other hand, by \eqref{eqn:1-4} and
\textbf{Lemma~\ref{lem:4-2}}, since $r-R(z)=(\rho-1)R(z)$, we have
\begin{align*}
    U(r,Z)\to-1,\qquad U(r,z)\to
    \begin{cases}1,&0<\rho<1,\\-1,&1<\rho<2.\end{cases}
\end{align*}
Hence the integrand on the right of \eqref{eqn:5-10} tends to
$\mathbf1_{(0,1)}(\rho)q'(q^{-1}(v))$ almost everywhere and is bounded
by $\|\nabla U\|_\infty$ on a fixed rectangle. By dominated convergence
and the substitution $v=q(u)$, the limit in \eqref{eqn:5-10} is
\begin{align*}
    \int_0^1\!\int_{-1}^1 q'(q^{-1}(v))\dd v\dd\rho
    =\int_\R q'(u)^2\dd u=m_s .
\end{align*}
Combining this limit with the estimate on $E_t$, we obtain the
first assertion of \eqref{eqn:5-9}.

For $z\geq2Z$, we have $z^{1-\beta}\leq2\int_{z/2}^z t^{-\beta}\dd t$.
Since $Z$ is fixed, by \textbf{Lemma~\ref{lem:5-1}} and
$\mathcal F(R(t))\geq c_0R(t)^{-\beta}$ we obtain
\begin{align*}
    |\mathcal J(z)|&\leq C\left(1+\int_Z^z t^{-\beta}\dd t\right)\\
    &\leq C+\frac C{c_0}\int_Z^z
    \left(\frac{R(t)}t\right)^\beta\mathcal F(R(t))\dd t .
\end{align*}
Since $R(t)/t\to0$ and $R(z)\to\infty$, by \eqref{eqn:5-8} we have
$\mathcal J(z)=o(R(z)+S(z))$.
\end{proof}

\subsection{A sufficient condition for the asymptotic formula}

We can now prove the assertion at the beginning of this section.
Suppose that $\mathcal D(t)\sim\mathcal F(R(t))$ as $t\to\infty$.
Then we can write $\mathcal D(t)=(1+\eta(t))\mathcal F(R(t))$
with $\eta(t)\to0$. The relative error is measurable and locally
bounded by \eqref{eqn:2-15}, \eqref{eqn:5-5} and the positivity of
$\mathcal F(R(t))$ on compact height intervals. By \eqref{eqn:5-8}, we have
\begin{align*}
    \int_Z^z\mathcal D(t)\dd t=S(z)+o(R(z)+S(z)).
\end{align*}
Substituting \eqref{eqn:5-9} into \eqref{eqn:5-3} yields
$cm_sR-S=o(R+S)$. Hence the function $\delta$ defined by
$\delta(z)=(cm_sR-S)/(R+S)$ tends to zero as $z\to\infty$.
Solving for $S/R$, we obtain
\begin{align*}
    (cm_s-\delta)R=(1+\delta)S,\qquad
    \frac{S}{R}=\frac{cm_s-\delta}{1+\delta}\longrightarrow cm_s>0.
\end{align*}
In particular $S\to\infty$, and we have proved
\begin{align}\label{eqn:5-11}
    \mathcal D(z)\sim\mathcal F(R(z))
    \quad\Longrightarrow\quad
    cm_s R(z)\sim\int_Z^z\mathcal F(R(t))\dd t .
\end{align}

\section{Proofs of \textup{\textbf{Theorems~\ref{thm:1-2}--\ref{thm:1-5}}}}\label{sec:6}

By \eqref{eqn:5-11}, it suffices to find the asymptotic behavior of
$\mathcal D(z)$ in \eqref{eqn:5-2} and to determine $R(z)$ from
the resulting integral relation.

\subsection{The limiting profile after rescaling by the radius}

Since $U(R(z),z)=\alpha$, it is natural to consider $U(RX,z+RT)$,
where $R=R(z)$, $X\in\R^n$ and $T\in\R$. We will show that the
limit is $1$ for $|X|<1$ and $-1$ for $|X|>1$.
Let $W(r,y)$ be the extension of $2\mathbf1_{B_1^n}-1$ in
$\R^{n+1}_+$, where $r=|X|$. Let's define
\begin{align*}
    A_*(r)=d_s\int_0^\infty y^a W_r^2\dd y,\qquad
    T_*(r)=\frac{d_s}{2}\int_0^\infty y^a(W_r^2-W_y^2)\dd y
    \quad(r\ne1).
\end{align*}
Here $a=1-\beta$ and $\beta=2s$. At $r=0$ we take the radial
derivatives along the $e_1$-axis.

\begin{lemma}\label{lem:6-1}
Let $\lambda=h/R$ be as in \textbf{Section~\ref{sec:5}}. As $z\to\infty$, we have
\begin{align}\label{eqn:6-1}
    R^\beta T(h,z)\longrightarrow T_*(\lambda),\qquad
    R^\beta P(h,z)\to0 .
\end{align}
If $n\geq2$ and $\beta<1$, then
\begin{align}\label{eqn:6-2}
    R^\beta I_h(z)\longrightarrow\int_{1/2}^\infty A_*(r)\frac{\dd r}{r}.
\end{align}
\end{lemma}

\begin{proof}
Let $M>0$ be fixed. By \textbf{Lemma~\ref{lem:4-2}}, we have $R=o(z)$
and $R'(z)\to0$. Since $z-MR\to\infty$, by the mean value theorem
we obtain
\begin{align*}
    \sup_{|T|\leq M}\left|\frac{R(z+RT)}R-1\right|
    \leq M\sup_{|t-z|\leq MR}|R'(t)|\longrightarrow0 .
\end{align*}
In particular, if $t=z+RT$, $|T|\leq M$ and $|X|\ne1$ is fixed, then
\begin{align*}
    R|X|-R(t)=R\bigl(|X|-1+o(1)\bigr)\longrightarrow
    \begin{cases}
    -\infty,&|X|<1,\\
    +\infty,&|X|>1.
    \end{cases}
\end{align*}
Hence by \textbf{Lemma~\ref{lem:4-2}}, for each fixed $T\in\R$ we have
\begin{align*}
    u^{(z)}(X,T):=U(RX,z+RT)\to 2\mathbf1_{B_1^n}(X)-1
    \qquad (|X|\ne1).
\end{align*}

To find the limit of the extension, we notice that
$R^dP_{Ry}^{(d)}(RH)=P_y^{(d)}(H)$ by \eqref{eqn:2-9}.
Taking $d=n+1$ and changing variables in the convolution, we have
\begin{align*}
    V(RX,z+RT,Ry)
    =\int_{\R^{n+1}}P_y^{(n+1)}(X-\xi,T-\tau)
    u^{(z)}(\xi,\tau)\dd\xi\dd\tau.
\end{align*}
The limiting trace is independent of $\tau$. By the formula
following \eqref{eqn:2-9}, we have
\begin{align*}
    \int_\R P_y^{(n+1)}(X-\xi,T-\tau)\dd\tau=P_y^{(n)}(X-\xi).
\end{align*}
For $(X,T,y)$ in any compact subset of
$\{y>0\}$, the kernel and its first derivatives are bounded by
$C(1+|(\xi,\tau)|)^{-n-1-\beta}$. In fact, for each such compact
subset $K$, the function $W^{(z)}(X,T,y)=V(RX,z+RT,Ry)$ satisfies
\begin{align*}
    \|W^{(z)}-W\|_{C^1(K)}
    &\leq C_K\int_{\R^{n+1}}
    \frac{|u^{(z)}(\xi,\tau)-(2\mathbf1_{B_1^n}(\xi)-1)|}
    {(1+|(\xi,\tau)|)^{n+1+\beta}}\dd\xi\dd\tau\longrightarrow0
\end{align*}
by dominated convergence. In radial coordinates we write
$W^{(z)}(r,T,y)=W^{(z)}(re_1,T,y)$. We have proved
\begin{align}\label{eqn:6-3}
    W^{(z)}(X,T,y)\longrightarrow W(|X|,y)
    \quad\textnormal{in } C^1_{\rm loc}(\{y>0\}).
\end{align}
To pass to the limit near $y=0$, we estimate the oscillation of
$u^{(z)}$ at $P_*=(\lambda e_1,0)$. Let $P_0=(he_1,z)$.
Since $h\leq R/2$ and $R'(z)\to0$, for all sufficiently large $z$
and all $(x,t)\in B_{R/8}(P_0)$ we have
\begin{align*}
    |x|\leq h+R/8\leq5R/8,\qquad
    R(t)\geq R-(R/8)\sup_{|u-z|\leq R/8}|R'(u)|\geq7R/8.
\end{align*}
Hence $|x|\leq3R(t)/4$. By \eqref{eqn:4-3} and the gradient
estimate in \textbf{Lemma~\ref{lem:4-3}}, on $B_{1/8}(P_*)$ we have
\begin{align*}
    0\leq1-u^{(z)}\leq CR^{-\beta},\qquad
    |\nabla u^{(z)}|=R|\nabla U|\leq CR^{1-\beta/2}.
\end{align*}
We choose $\nu=2\beta/(2+\beta)$, so that
$\beta/2<\nu<\min\{\beta,1\}$. For $|H|\leq1/8$, by the two
bounds above and $\min\{A,B\}\leq A^{1-\nu}B^\nu$ for $A,B\geq0$,
we obtain
\begin{align*}
    |u^{(z)}(P_*-H)-u^{(z)}(P_*)|
    &\leq C\min\{R^{-\beta},R^{1-\beta/2}|H|\}\\
    &\leq CR^{-\beta(1-\nu)+(1-\beta/2)\nu}|H|^\nu
    = C|H|^\nu .
\end{align*}
This bound also holds for $|H|>1/8$ since $|u^{(z)}|\leq1$.

For $d=n+1$ and $P_y=P_y^{(d)}$, by \eqref{eqn:2-9} we have
\begin{align*}
    \int_{\R^d}\nabla P_y(H)\dd H=0,\qquad
    |\nabla P_y(H)|\leq C y^{-d-1}(1+|H|/y)^{-d-\beta},
\end{align*}
where the gradient includes the derivative in $y$. Subtracting
$u^{(z)}(P_*)$ in the convolution and using $|H|=yt$, we obtain
\begin{align*}
    |\nabla W^{(z)}(P_*,y)|
    &\leq C\int_{\R^d}|\nabla P_y(H)|\,|H|^\nu\dd H\\
    &\leq Cy^{\nu-1}\int_0^\infty
        \frac{t^{d-1+\nu}}{(1+t)^{d+\beta}}\dd t
    \leq Cy^{\nu-1},
\end{align*}
since $\nu<\beta$. For $y\geq1$ we use $\|\nabla P_y\|_1\leq C/y$.
Consequently
\begin{align*}
    y^a|\nabla W^{(z)}(P_*,y)|^2
    &\leq C\begin{cases}y^{2\nu-\beta-1},&0<y<1,\\
                       y^{-1-\beta},&y\geq1,\end{cases}\\
    \int_0^1 y^{2\nu-\beta-1}\dd y+
    \int_1^\infty y^{-1-\beta}\dd y
    &=\frac1{2\nu-\beta}+\frac1\beta<\infty .
\end{align*}

At $P_*$ each derivative of $W^{(z)}$ equals $R$ times the
corresponding derivative of $V$ at $(P_0,Ry)$. Writing $u=Ry$
in the defining integrals and using
$R^\beta u^a R^{-2}\dd u=R^{\beta+a-1}y^a\dd y=y^a\dd y$, we have
\begin{align*}
    R^\beta T(h,z)
    &=\frac{d_s}{2}\int_0^\infty y^a
    \bigl[(\partial_r W^{(z)})^2-(\partial_T W^{(z)})^2
    -(\partial_y W^{(z)})^2\bigr]\dd y
    -R^\beta F(U(h,z)),\\
    R^\beta P(h,z)
    &=d_s\int_0^\infty y^a\partial_r W^{(z)}\,\partial_T W^{(z)}\dd y.
\end{align*}
Since $F(1)=F'(1)=0$, we have
\begin{align*}
    0\leq R^\beta F(U(h,z))
       \leq CR^\beta(1-U(h,z))^2\leq CR^{-\beta}\to0 .
\end{align*}
By \eqref{eqn:6-3}, $\partial_T W^{(z)}\to0$ and the other two
derivatives converge to $W_r$ and $W_y$ at $(\lambda,y)$ for every
$y>0$. The integrable bound above applies to every product of two
derivatives. By dominated convergence, we obtain \eqref{eqn:6-1}.

It remains to prove \eqref{eqn:6-2} when $n\geq2$ and $\beta<1$.
The integral defining $A_*(1)$ may be infinite, but its value at
$r=1$ does not affect \eqref{eqn:6-2}. Let's define
$J_z(y)=\int_{1/2}^\infty|\partial_r W^{(z)}(r,0,y)|^2\dd r/r$.
If $\rho=Rr$ and $u=Ry$, then $\dd\rho/\rho=\dd r/r$ and
$V_r(\rho,z,u)=R^{-1}\partial_r W^{(z)}(r,0,y)$.
By \eqref{eqn:5-5}, we obtain
\begin{align*}
    R^\beta I_h(z)&=d_s R^{\beta+a+1-2}\int_0^\infty y^a J_z(y)\dd y
    =d_s\int_0^\infty y^a J_z(y)\dd y,\\
    J_z(y)&=R^2\int_{R/2}^\infty V_r(\rho,z,Ry)^2\frac{\dd\rho}{\rho}
    =R D_z(Ry)\leq C\min\{R,y^{-1},y^{-2}\}.
\end{align*}
To find the limit of $J_z(y)$ for fixed $y>0$, we use the
monotonicity of $W^{(z)}$ in $r$. Since $|W^{(z)}|\leq1$ and
$|\partial_r W^{(z)}|\leq C/y$, for any $M>1$ we have
\begin{align*}
    \int_M^\infty|\partial_r W^{(z)}|^2\frac{\dd r}{r}
    \leq\frac{C}{My}\int_M^\infty(-\partial_r W^{(z)})\dd r
    \leq\frac{2C}{My}.
\end{align*}
By \eqref{eqn:6-3}, the derivatives converge uniformly for
$1/2\leq r\leq M$. Since the last bound tends to zero as $M\to\infty$
uniformly in $z$, we have $J_z(y)\to\int_{1/2}^\infty W_r^2\dd r/r$.
Here we use the assumption $0<\beta<1$ to integrate in $y$. In fact,
\begin{align*}
    y^a J_z(y)\leq C\min(y^{-\beta},y^{-1-\beta}),\qquad
    \int_0^1y^{-\beta}\dd y+\int_1^\infty y^{-1-\beta}\dd y
    =\frac1{1-\beta}+\frac1\beta.
\end{align*}
By the dominated convergence theorem and Tonelli's theorem, we obtain
\eqref{eqn:6-2}.
\end{proof}

\subsection{The case of one transverse variable}

If $n=1$, then $h=0$ and $I_h=0$. By \eqref{eqn:5-2} and
\textbf{Lemma~\ref{lem:6-1}}, we only need to compute $-T_*(0)$.
Since $W$ is even in the transverse variable, we have $W_r(0,y)=0$.
Let $p_s=p_{1,s}=\Gamma(s+1/2)/(\sqrt\pi\Gamma(s))$. Using $x=yt$
in the Poisson integral and differentiating with respect to $y$, we obtain
\begin{align*}
    W(0,y)+1&=2p_s\int_{-1}^1\frac{y^{2s}\dd x}{(x^2+y^2)^{s+1/2}}
    =4p_s\int_0^{1/y}(1+t^2)^{-s-1/2}\dd t,\\
    W_y(0,y)&=-4p_sy^{-2}(1+y^{-2})^{-s-1/2}
    =-4p_s\frac{y^{2s-1}}{(1+y^2)^{s+1/2}} .
\end{align*}
By \eqref{eqn:5-2} and \eqref{eqn:6-1}, with $t=y^2$ we have
\begin{equation}\label{eqn:6-4}
    \begin{aligned}
    \lim_{z\longrightarrow\infty}R^\beta\mathcal D(z)
    &=-T_*(0)=\frac{d_s}{2}\int_0^\infty y^{1-2s}W_y(0,y)^2\dd y\\
    &=8d_sp_s^2\int_0^\infty\frac{y^{2s-1}}{(1+y^2)^{2s+1}}\dd y\\
    &=4d_sp_s^2\int_0^\infty\frac{t^{s-1}}{(1+t)^{2s+1}}\dd t
    =4d_sp_s^2\mathrm B(s,s+1)=\kappa_s .
    \end{aligned}
\end{equation}
To verify the last equality, we use \eqref{eqn:2-4} and the duplication
formula $\Gamma(2s+1)=2^{2s}\Gamma(s+1/2)\Gamma(s+1)/\sqrt\pi$. In fact,
\begin{align*}
    4d_sp_s^2\mathrm B(s,s+1)
    &=4\frac{2^{2s-1}\Gamma(s)}{\Gamma(1-s)}
    \frac{\Gamma(s+1/2)^2}{\pi\Gamma(s)^2}
    \frac{\Gamma(s)\Gamma(s+1)}{\Gamma(2s+1)}\\
    &=\frac{2^{2s+1}\Gamma(s+1/2)^2\Gamma(s+1)}
    {\pi\Gamma(1-s)\Gamma(2s+1)}
    =\frac{2\Gamma(s+1/2)}{\sqrt\pi\Gamma(1-s)} .
\end{align*}

\subsection{The fractional curvature of the unit ball}

If $n\geq2$ and $0<\beta<1$, then $h=R/2$. In this case both
$I_h(z)$ and $T(h,z)$ contribute to the limit of $R^\beta\mathcal D(z)$.
By \textbf{Lemma~\ref{lem:6-1}}, it suffices to prove the following identity.

\begin{lemma}\label{lem:6-2}
If $n\geq2$ and $\beta=2s<1$, then
\begin{align*}
    (n-1)\int_{1/2}^\infty\frac{A_*(r)}r\dd r-T_*(1/2)
    =\kappa_{n,s},
\end{align*}
where $\kappa_{n,s}$ is defined by \eqref{eqn:1-6}.
\end{lemma}

\begin{proof}
Let $B=B_1^n$ and $\omega=|\mathbb S^{n-1}|$. We compute the
energy of $W$ from the trace $2\mathbf1_B$ of $1+W$.
The fractional perimeter in our notation is defined by
\begin{align*}
    \operatorname{Per}_\beta(B)=
    \int_B\int_{B^c}\frac{\dd u\dd x}{|u-x|^{n+\beta}} .
\end{align*}
Since $n\geq2$ and $0<\beta=2s<1$, we may apply the formula of
Garofalo~\cite[Proposition~1.1, (1.3) and (1.7)]{Garofalo}.
His integral counts both orders of each pair. Hence
$P_s(B)=2\operatorname{Per}_\beta(B)$. Since
$\omega=n|B|$ and $|B|=\pi^{n/2}/\Gamma(1+n/2)$, we have
\begin{align*}
    \frac{\operatorname{Per}_\beta(B)}{\omega}
    &=\frac{|B|^{-2s/n}}{2n}\frac{P_s(B)}{|B|^{(n-2s)/n}}\\
    &=\frac{\Gamma(1+n/2)^{2s/n}}{2n\pi^s}
    \frac{n\pi^{n/2+s}\Gamma(1-2s)}
    {s\Gamma(1+n/2)^{2s/n}\Gamma(1-s)\Gamma(1+n/2-s)}\\
    &=\frac{\pi^{n/2}\Gamma(1-\beta)}
    {\beta\Gamma(1-s)\Gamma(1+(n-\beta)/2)}.
\end{align*}
By the duplication and recurrence formulas for the gamma function,
\begin{align*}
    \Gamma(1-\beta)
    &=2^{-\beta}\Gamma((1-\beta)/2)\Gamma(1-s)/\sqrt\pi,\\
    \Gamma(1+(n-\beta)/2)&=\tfrac{n-\beta}{2}\Gamma((n-\beta)/2).
\end{align*}
Substituting these identities, we obtain
\begin{align*}
    \frac{\operatorname{Per}_\beta(B)}{\omega}
    =\frac{2^{1-\beta}\pi^{(n-1)/2}\Gamma((1-\beta)/2)}
    {\beta(n-\beta)\Gamma((n-\beta)/2)} .
\end{align*}

Since $\operatorname{Per}_\beta(B)<\infty$, we have
$2\mathbf1_B\in H^s(\R^n)$. The squared difference of its values
at two points equals $4$ on $B\times B^c$ and $B^c\times B$, and
vanishes elsewhere. By applying \eqref{eqn:2-11} to $W+1$, we obtain
\begin{align*}
    E:=\frac{d_s}{2}\int_{\R^{n+1}_+}y^a|\nabla W|^2\dd x\dd y
    =\frac{C_{n,s}}4\cdot 2\cdot4\operatorname{Per}_\beta(B)
    =2C_{n,s}\operatorname{Per}_\beta(B).
\end{align*}

We compute the left-hand side of the lemma by varying the radius of
the ball. To obtain the factor $1/r$ in the integral, we choose the
radial displacement $b(r)$ so that $r^{n-1}b(r)=1$ for $r\geq 1/2+\delta$.

Let $h_0=1/2$ and $0<\delta<1/4$. Choose a smooth nondecreasing
function $\eta$ which vanishes on $[0,h_0]$ and equals one on
$[h_0+\delta,\infty)$. For $r>0$, let's define
\begin{align*}
    b(r)=r^{1-n}\eta(r),\qquad \rho_t(r)=r+tb(r),\qquad
    J_t(r)=\rho_t(r)^{n-1}\rho_t'(r).
\end{align*}
We take $b(0)=0$. Since $b/r$ and $b'$ are bounded for fixed $\delta$,
both $\rho_t(r)/r$ and $\rho_t'(r)$ lie in $[1/2,2]$ for small $|t|$.
Hence $\rho_t$ maps $[0,\infty)$ bijectively onto itself and
$\rho_t(1)=1+t$. The function $W_t$ defined by
$W_t(\rho_t(r),y)=1+W(r,y)$ has trace $2\mathbf1_{(1+t)B}$.
Indeed, the radial change of variables has bounded Jacobian
$J_t(r)/r^{n-1}$, so it preserves convergence of the traces in $L^2$.
Here $1+W(\cdot,y)\to 2\mathbf1_B$ in $L^2$ by the approximate
identity property of the Poisson kernel. By Young's inequality,
\begin{align*}
    \|W_t(\cdot,y)\|_2
    &\leq C\|P_y^{(n)}*(2\mathbf1_B)\|_2
    \leq 2C\min\{|B|^{1/2},\, |B|y^{-n/2}\|P_1^{(n)}\|_2\},\\
    \int_0^\infty y^a\|W_t(\cdot,y)\|_2^2\dd y
    &\leq C\left(\frac1{2-\beta}+\frac1{n+\beta-2}\right)<\infty .
\end{align*}
Since $(W_t)_r(\rho_t(r),y)=W_r(r,y)/\rho_t'(r)$ and
$(W_t)_y(\rho_t(r),y)=W_y(r,y)$, its energy is
\begin{align*}
    E(t)=\frac{\omega d_s}2\int_0^\infty\!\int_0^\infty
    y^a\left(\frac{W_r^2}{\rho_t'(r)^2}+W_y^2\right)J_t(r)\dd y\dd r .
\end{align*}
The integrand and its derivative in $t$ are bounded by
$C_\delta y^a|\nabla W|^2r^{n-1}$, which is integrable since $E<\infty$.
By the minimizing property of the Poisson extension
\cite[Section~3.1, (3.2)--(3.3) and Proposition~3.7]{CSireI}
and \eqref{eqn:2-11}, we have
\begin{align*}
    E(t)&\geq K_{n,s}(2\mathbf1_{(1+t)B})
      =(1+t)^{2n-(n+\beta)}K_{n,s}(2\mathbf1_B)
      =(1+t)^{n-\beta}E .
\end{align*}
Here we scaled both variables in $K_{n,s}$ by $1+t$.
Since $E(0)=E$, the difference has a minimum at zero and
$E'(0)=(n-\beta)E$. On the other hand,
\begin{align*}
    \left.\partial_t J_t\right|_{t=0}
    &=(r^{n-1}b)'=\eta',\qquad
    r^{n-1}b'=\eta'-\frac{n-1}{r}\eta,\\
    \frac{d_s}2\int_0^\infty y^a(W_r^2+W_y^2)\dd y
    &=A_*(r)-T_*(r)\qquad(r\ne1).
\end{align*}
Since $\left.\partial_t(\rho_t')^{-2}\right|_{t=0}=-2b'$,
differentiating under the integral sign yields
\begin{align*}
    \frac{(n-\beta)E}{\omega}
    &=\int_0^\infty\bigl[\eta'(A_*-T_*)-r^{n-1}b'A_*\bigr]\dd r\\
    &=(n-1)\int_{h_0}^\infty\eta(r)A_*(r)\frac{\dd r}{r}
       -\int_{h_0}^{h_0+\delta}\eta'(r)T_*(r)\dd r .
\end{align*}
The first integral converges as $\delta\downarrow0$ by dominated
convergence, since
\begin{align*}
    \int_{h_0}^\infty A_*(r)\frac{\dd r}{r}
    \leq h_0^{-n}\int_0^\infty A_*(r)r^{n-1}\dd r
    \leq \frac{2E}{\omega h_0^n}.
\end{align*}
For $|r-h_0|\leq1/4$, the trace $w=2\mathbf1_B-1$ is constant
on $B_{1/4}^n(re_1)$. Hence $|w(re_1-H)-w(re_1)|\leq C|H|^\nu$
for all $H$, with $\nu=2\beta/(2+\beta)$. Applying the kernel
estimate in the proof of \textbf{Lemma~\ref{lem:6-1}} in dimension
$n$, we obtain the same integrable bound for $y^a|\nabla W|^2$,
uniformly for these $r$. By dominated convergence, $T_*$ is
continuous at $h_0$. Since $\eta'\geq0$ and
$\int_{h_0}^{h_0+\delta}\eta'\dd r=1$, we obtain
\begin{align*}
    \left|\int_{h_0}^{h_0+\delta}\eta'T_*\dd r-T_*(h_0)\right|
    \leq\max_{h_0\leq r\leq h_0+\delta}|T_*(r)-T_*(h_0)|\to0 .
\end{align*}
Consequently,
\begin{align*}
    (n-1)\int_{1/2}^\infty A_*(r)\frac{\dd r}{r}-T_*(1/2)
    =\frac{(n-\beta)E}{\omega}
    =2C_{n,s}(n-\beta)\frac{\operatorname{Per}_\beta(B)}{\omega}.
\end{align*}
Since $\beta=2s$ and $|\Gamma(-s)|=\Gamma(1-s)/s$, by
\eqref{eqn:2-1} and the above formula for $\operatorname{Per}_\beta(B)$,
we have
\begin{align*}
    \frac{(n-\beta)E}{\omega}
    &=2\frac{2^\beta s\Gamma(n/2+s)}{\pi^{n/2}\Gamma(1-s)}
    \frac{2^{1-\beta}\pi^{(n-1)/2}\Gamma((1-\beta)/2)}
    {\beta\Gamma((n-\beta)/2)}\\
    &=\frac{2\Gamma(n/2+s)\Gamma(1/2-s)}
    {\sqrt\pi\Gamma(1-s)\Gamma(n/2-s)}
    =\kappa_{n,s}.\qedhere
\end{align*}
\end{proof}

The same constant has a geometric interpretation. For the smooth
unit ball and $0<\beta<1$, the first variation formula
\cite[Theorem~6.1, (6.9) and (6.12)]{FFMMM} applies to the even kernel
$K(x)=|x|^{-n-\beta}$, since $|x||\nabla K|=(n+\beta)K$ and
$\operatorname{Per}_\beta(B)<\infty$. A smooth compactly supported
vector field equal to $x$ near $\overline B$ has normal speed one
on $\partial B$ and maps $B$ to $e^tB$ under its flow for small $|t|$.
By rotation invariance and the scaling above, we obtain
\begin{align*}
    \PV\int_{\R^n}\frac{\mathbf1_{B^c}(u)-\mathbf1_B(u)}{|u-e_1|^{n+\beta}}\dd u
    &=\frac1\omega\left.\frac{\dd}{\dd t}
      \bigl(e^{(n-\beta)t}\operatorname{Per}_\beta(B)\bigr)\right|_{t=0}
      =\frac{\kappa_{n,s}}{2C_{n,s}} .
\end{align*}
We return to \eqref{eqn:5-2}. Since $h'$ is bounded, by
\eqref{eqn:6-1} we have $R^\beta h'P(h,z)\to0$. It follows from
\eqref{eqn:6-2} and \textbf{Lemma~\ref{lem:6-2}} that for $n\geq2$ and $\beta<1$,
\begin{align}\label{eqn:6-5}
    R^\beta\mathcal D(z)\longrightarrow
    (n-1)\int_{1/2}^\infty A_*(r)\frac{\dd r}{r}-T_*(1/2)=\kappa_{n,s}.
\end{align}

\subsection{The contribution of the layer for higher orders}

For $n\geq2$ and $\beta\geq1$, the bound $Cy^{-\beta}$ used in the
proof of \eqref{eqn:6-2} is no longer integrable near $y=0$.
We will estimate $I_h$ directly by studying $V$ near $r=R(z)$.

\begin{lemma}\label{lem:6-3}
If $n\geq2$ and $\beta\geq1$, then
\begin{align*}
    RI_h(z)\sim
    \begin{cases}
    \sigma_s,&\beta>1,\\
    (2/\pi)\log R,&\beta=1 .
    \end{cases}
\end{align*}
\end{lemma}

\begin{proof}
By \eqref{eqn:5-5}, it suffices to estimate $D_z(y)$ and integrate
with respect to $y$. For $y>0$ and $\ell>0$ with $\ell=o(R)$,
let's define $t$ and $v$ for $r\geq R/2$ by
\begin{align*}
    r=R+\ell t,\qquad v(t)=V(R+\ell t,z,y),\qquad v'(t)=\ell V_r(r,z,y).
\end{align*}
Since $r=R/2$ corresponds to $t=-R/(2\ell)$, by the definition
of $D_z(y)$ in \textbf{Section~\ref{sec:5}}, we have
\begin{align}\label{eqn:6-6}
    \ell D_z(y)
    =\ell R\int_{-R/(2\ell)}^\infty
    \frac{|v'(t)|^2}{\ell^2}\frac{\ell\dd t}{R+\ell t}
    =\int_{-R/(2\ell)}^\infty\frac{|v'(t)|^2}{1+\ell t/R}\dd t .
\end{align}
We will take $\ell=1$ or $\ell=y$. In either case, by
\eqref{eqn:2-13}, we have $0\leq-v'\leq C\ell\min(1,y^{-1})\leq C$.
We claim that if $v\to v_*$ in $C^1_{\rm loc}(\R)$ and
$v_*(\pm\infty)=\mp1$, then $\ell D_z(y)\to\int_\R |v_*'|^2\dd t$.
To see this, extend $p_z=-v'$ and $w_z=(1+\ell t/R)^{-1}$ by zero
to $t<-R/(2\ell)$. Then $p_z\to p=-v_*'$ pointwise, $0\leq p_z\leq C$,
$0\leq w_z\leq2$ and $w_z\to1$. By Fatou's lemma and $|v|\leq1$,
\begin{align*}
    2=\int_\R p\dd t
    \leq\liminf_{z\to\infty}\int_\R p_z\dd t
    \leq\limsup_{z\to\infty}\bigl(v(-R/(2\ell))+1\bigr)\leq2 .
\end{align*}
By Scheff\'e's lemma~\cite{Scheffe}, $\|p_z-p\|_1\to0$. Since
$p^2\leq Cp\in L^1$, by \eqref{eqn:6-6} and dominated convergence
we have
\begin{align*}
    \left|\ell D_z(y)-\int_\R p^2\dd t\right|
    &\leq\int_\R w_z|p_z-p|(p_z+p)\dd t+\int_\R|w_z-1|p^2\dd t\\
    &\leq4C\|p_z-p\|_1+\int_\R |w_z-1|p^2\dd t\longrightarrow0 .
\end{align*}

\noindent (a) Suppose that $\beta>1$. Let $y>0$ be fixed and take
$\ell=1$. By \eqref{eqn:4-1}, we have $U(Re_1+X,z+T)\to q(-X_1)$.
Integrating in the remaining variables in the Poisson integral as
in the proof of \eqref{eqn:6-3}, we obtain
\begin{align*}
    v(t)\longrightarrow\int_\R P_y^{(1)}(t-u)q(-u)\dd u
    =Q(-t,y),\qquad v'(t)\longrightarrow-Q_t(-t,y)
\end{align*}
locally uniformly in $t$, where $Q=P_y^{(1)}*q$. Since
$q(\pm\infty)=\pm1$ and the integral of $P_y^{(1)}$ equals one, we
have $Q(\pm\infty,y)=\pm1$ by the dominated convergence theorem.
It follows from the claim and \eqref{eqn:5-5} that
\begin{align*}
    D_z(y)\longrightarrow\int_\R Q_t(t,y)^2\dd t,\qquad
    y^aD_z(y)\leq C
    \begin{cases}
    y^{1-\beta},&0<y\leq1,\\
    y^{-\beta},&y\geq1
    \end{cases}
\end{align*}
where the integrals of the two powers on the indicated intervals
are $1/(2-\beta)$ and $1/(\beta-1)$, respectively. Since $1<\beta<2$,
both integrals are finite. By the dominated convergence theorem and
\eqref{eqn:2-16}, we have
\begin{align*}
    RI_h=d_s\int_0^\infty y^aD_z(y)\dd y
    \longrightarrow d_s\int_0^\infty y^a\int_\R Q_t(t,y)^2\dd t\dd y
    =\sigma_s.
\end{align*}

\noindent (b) Suppose that $\beta=1$. In this case the bound
$C/y$ for $y\geq1$ is insufficient. We claim that $yD_z(y)\to2/\pi$
whenever $z\to\infty$, $y\to\infty$ and $y/R\to0$.

Let $\ell=y$ along any such sequence. Since $R=o(z)$, we have
$z-Cy\to\infty$ for any fixed $C>0$. For $|X|,|T|\leq C$, we obtain
\begin{align*}
    \frac{|Re_1+yX|-R}{y}
    &=X_1+\frac{y(|X|^2-X_1^2)}{|Re_1+yX|+R+yX_1}
    =X_1+O_C(y/R),\\
    \left|\frac{R(z+yT)-R}{y}\right|
    &\leq C\sup_{|u-z|\leq Cy}|R'(u)|\longrightarrow0.
\end{align*}
For $X_1\ne0$, the difference $|Re_1+yX|-R(z+yT)=y(X_1+o(1))$
tends to $+\infty$ if $X_1>0$ and to $-\infty$ if $X_1<0$.
By \textbf{Lemma~\ref{lem:4-2}}, we have
$U(Re_1+yX,z+yT)\to\sgn(-X_1)$.

Since $\ell=y$, the height of the extension in the new variables
is one. For $s=1/2$, we have $P_1^{(1)}(t)=1/(\pi(1+t^2))$.
As in the proof of \eqref{eqn:6-3}, $v$ converges in $C^1_{\rm loc}$ to
\begin{align*}
    v_*(t)&=\int_\R\frac{\sgn(-u)}{\pi(1+(t-u)^2)}\dd u\\
    &=\frac2\pi\int_{-\infty}^0\frac{\dd u}{1+(t-u)^2}-1
    =\frac2\pi\int_t^\infty\frac{\dd w}{1+w^2}-1
    =-\frac2\pi\arctan t .
\end{align*}
Since $v_*(\pm\infty)=\mp1$ and $v_*'(t)=-2/(\pi(1+t^2))$,
by the conclusion following \eqref{eqn:6-6} and the change of
variables $t=\tan u$, we obtain
\begin{align*}
    yD_z(y)\longrightarrow
    \frac4{\pi^2}\int_\R\frac{\dd t}{(1+t^2)^2}
    =\frac4{\pi^2}\int_{-\pi/2}^{\pi/2}\cos^2u\dd u
    =\frac2\pi .
\end{align*}
Since $a=0$ and $d_{1/2}=1$, by \eqref{eqn:5-5} we have
$RI_h=\int_0^\infty D_z(y)\dd y$ and
\begin{align*}
    \int_0^1D_z(y)\dd y+\int_R^\infty D_z(y)\dd y
    \leq C+CR\int_R^\infty y^{-2}\dd y=2C .
\end{align*}
On $1<y<R$ we change variables by $y=R^u$, so that
$\dd y=R^u\log R\dd u$. For each $0<u<1$, we have
$R^u\to\infty$ and $R^u/R\to0$. Hence $R^uD_z(R^u)\to2/\pi$.
Since $0\leq R^uD_z(R^u)\leq C$ by \eqref{eqn:5-5}, the dominated
convergence theorem yields
\begin{align*}
    \frac{RI_h}{\log R}=\int_0^1R^u D_z(R^u)\dd u
    +O\left(\frac1{\log R}\right)\longrightarrow\int_0^1\frac2\pi\dd u
    =\frac2\pi .\qedhere
\end{align*}
\end{proof}

\subsection{The asymptotic behavior of the level surfaces}

\begin{proof}[Proof of \textbf{Theorems~\ref{thm:1-2}--\ref{thm:1-5}}]
We claim that $\mathcal D(z)\sim\mathcal F(R(z))$ in all four cases.
For $n=1$ this follows from \eqref{eqn:6-4}, and for $n\geq2$ and
$\beta<1$ it follows from \eqref{eqn:6-5}. Suppose that $n\geq2$
and $\beta\geq1$. Since $h'$ is bounded, by \eqref{eqn:6-1} we have
$|T(h,z)|+|h'P(h,z)|\leq CR^{-\beta}$. On the other hand, by
\textbf{Lemma~\ref{lem:6-3}}, we have
\begin{align*}
    \frac{R^{-\beta}}{I_h}=\frac{R^{1-\beta}}{RI_h}\sim
    \begin{cases}
    R^{1-\beta}/\sigma_s\to0,&\beta>1,\\
    \pi/(2\log R)\to0,&\beta=1.
    \end{cases}
\end{align*}
It follows from \eqref{eqn:5-2} that
$\mathcal D(z)\sim(n-1)I_h(z)$ in these two cases.
By the definition of $\mathcal F$ in \eqref{eqn:1-14}, this proves
the claim.

To determine the asymptotic behavior of $R(z)$, we consider the
function $D$ defined by the following integral. By \eqref{eqn:5-11}
and the fundamental theorem of calculus, we have
\begin{align*}
    D(z):=\frac{S(z)}{cm_s}
    =\frac1{cm_s}\int_Z^z\mathcal F(R(t))\dd t\sim R(z),
    \qquad D'(z)=\frac{\mathcal F(R(z))}{cm_s}.
\end{align*}
In each case we can write $\mathcal F(v)=kv^{-\gamma}(\log v)^j$,
where $k,\gamma>0$ and $j\in\{0,1\}$. Since $D\sim R\to\infty$,
we have $\log D=\log R+\log(D/R)=\log R+o(1)$. For all sufficiently
large $z$, by the chain rule we obtain
\begin{align*}
    \frac{\dd}{\dd z}\left(\frac{D^{1+\gamma}}{(\log D)^j}\right)
    &=\frac{D^\gamma D'}{(\log D)^j}
       \left(1+\gamma-\frac{j}{\log D}\right)\\
    &=\frac{k}{cm_s}\left(\frac D R\right)^\gamma
       \left(\frac{\log R}{\log D}\right)^j
       \left(1+\gamma-\frac{j}{\log D}\right)
       \longrightarrow\frac{(1+\gamma)k}{cm_s}.
\end{align*}
Integrating from a fixed height at which $D>e$ and dividing by $z$,
we obtain
\begin{align*}
    \frac{D(z)^{1+\gamma}}{z(\log D(z))^j}
    \longrightarrow\frac{(1+\gamma)k}{cm_s}.
\end{align*}
Let $\theta\in(-1,1)$ be fixed. By \eqref{eqn:4-2}, we have
$R_\theta/R\to1$. It follows that $R_\theta/D\to1$ and
$\log R_\theta/\log D\to1$. Hence
\begin{align*}
    \frac{R_\theta^{1+\gamma}}{z(\log R_\theta)^j}
    =\left(\frac{R_\theta}{D}\right)^{1+\gamma}
    \left(\frac{\log D}{\log R_\theta}\right)^j
    \frac{D^{1+\gamma}}{z(\log D)^j}
    \longrightarrow\frac{(1+\gamma)k}{cm_s}.
\end{align*}
Since $H_\theta$ is the inverse of $R_\theta$ and
$H_\theta(r)\to\infty$ by \textbf{Lemma~\ref{lem:4-2}}, we may
take $z=H_\theta(r)$ in this limit. Using $R_\theta(H_\theta(r))=r$
and taking reciprocals, we obtain
\begin{align*}
    \lim_{r\longrightarrow\infty}\frac{H_\theta(r)(\log r)^j}{r^{1+\gamma}}
    =\frac{cm_s}{(1+\gamma)k}.
\end{align*}
For the four choices of $\mathcal F$ in \eqref{eqn:1-14}, the
corresponding values of $\gamma,j,k$ and the limits are as follows.
\begin{align*}
    \begin{array}{c|c|c}
    \textnormal{Range}&(\gamma,j,k)&\textnormal{Height limit as }r\longrightarrow\infty\\[2pt]\hline
    \rule{0pt}{17pt}n\geq2,\ 2s>1
    &(1,0,(n-1)\sigma_s)
    &\displaystyle\frac{H_\theta(r)}{r^2}\longrightarrow\frac{cm_s}{2(n-1)\sigma_s}\\[9pt]
    n\geq2,\ 2s=1
    &(1,1,2(n-1)/\pi)
    &\displaystyle\frac{H_\theta(r)\log r}{r^2}\longrightarrow\frac{\pi c m_{1/2}}{4(n-1)}\\[9pt]
    n\geq2,\ 2s<1
    &(2s,0,\kappa_{n,s})
    &\displaystyle\frac{H_\theta(r)}{r^{1+2s}}\longrightarrow\frac{cm_s}{(1+2s)\kappa_{n,s}}\\[9pt]
    n=1,\ 0<s<1
    &(2s,0,\kappa_s)
    &\displaystyle\frac{H_\theta(r)}{r^{1+2s}}\longrightarrow\frac{cm_s}{(1+2s)\kappa_s}
    \end{array}
\end{align*}
For $n\geq2$, the first three rows and the corresponding limits for
$R_\theta$ prove \textbf{Theorems~\ref{thm:1-2}--\ref{thm:1-4}}.

If $n=1$, then $\gamma=2s$ for all $0<s<1$. By the definition of
$\kappa_s$ in \eqref{eqn:1-5}, the last row yields \eqref{eqn:1-12}.
In particular, if $s=1/2$, then
\begin{align*}
    \kappa_{1/2}=\frac{2\Gamma(1)}{\sqrt\pi\Gamma(1/2)}=\frac2\pi,
    \qquad \frac{cm_{1/2}}{2\kappa_{1/2}}=\frac{\pi cm_{1/2}}4,
\end{align*}
which proves \eqref{eqn:1-13}. The limit for $R_\theta$ follows
by taking $k=\kappa_s$ and $j=0$ in the formula for the radius.
This completes the proof of \textbf{Theorem~\ref{thm:1-5}}.
\end{proof}

\appendix
\section{Interior estimates for equations with a constant drift}\label{sec:A}

In the proof of \textbf{Theorem~\ref{thm:1-1}} we pass to the limit in a
sequence of equations on expanding domains. We also take limits of
translates of a solution in \textbf{Section~\ref{sec:4}}. We derive the
estimate for the equation with drift from the parabolic estimates of
Fern\'andez-Real and Ros-Oton~\cite{FRROparabolic}.

\begin{lemma}\label{lem:A-1}
Let $d\geq1$, $0<s<1$, $b\in\R^d$ and let $D$ be an open subset of
$\R^d$. Suppose that $w\in L^\infty(\R^d)$ satisfies
\begin{align*}
    L_{d,s}w-b\cdot\nabla w+f(w)=0\quad\textnormal{in }\mathcal D'(D),
\end{align*}
where $f$ is of class $C^2$ in a neighborhood of
$[-\|w\|_\infty,\|w\|_\infty]$. Then $w$ has a classical
representative in $D$. Moreover, for any $K\Subset D$ and
$0<\eta<\min\{2s,1\}$, we have
\begin{align*}
    \|w\|_{C^{2,\eta}(K)}
    \leq C\bigl(d,s,\eta,|b|,\dist(K,D^c),\|w\|_\infty,\|f\|_{C^2}\bigr),
\end{align*}
where the $C^2$ norm of $f$ is taken on the above interval.
If $D=\R^d$, then the estimate holds on $\R^d$.

Suppose that $w_j$ satisfies the same equation in $D_j$, where
$D_j$ exhausts $\R^d$, $\|w_j\|_\infty\leq M$, and $b$, $s$ and
$f$ are independent of $j$. Assume that $f$ is of class $C^2$ in a
neighborhood of $[-M,M]$. Then every subsequence has a further
subsequence converging in $C^2$ on each compact subset of $\R^d$
to a solution in $\R^d$. On each compact subset we consider only
the indices for which it lies in $D_j$.
\end{lemma}

\begin{proof}
We write $\beta=2s$. Let $g=-f(w)$ in $D$ and $g=0$ on $D^c$.
For a nonnegative $\varphi\in C_c^\infty(B_1)$ with integral one,
let's define
\begin{align*}
    \varphi_\delta(X)=\delta^{-d}\varphi(X/\delta),\qquad
    w_\delta=\varphi_\delta*w,\qquad g_\delta=\varphi_\delta*g.
\end{align*}
Since both operators commute with translations, we have
$(L_{d,s}-b\cdot\nabla)w_\delta=g_\delta$ for $\dist(X,D^c)>\delta$.

For $B_{2r}(X_0)\subset D$ and $0<\delta<r\leq1$, we choose
$\rho=\min\{r/6,(r/(4+4|b|))^{1/\beta}\}$. To remove the drift,
let's define
\begin{align*}
    X=X_0+\rho Y-b\rho^\beta\tau,\qquad v(\tau,Y)=w_\delta(X).
\end{align*}
For $-1<\tau<0$ and $Y\in B_3$, we have
$|X-X_0|\leq3\rho+|b|\rho^\beta\leq3r/4$. By the chain rule
and the change of variables $H'=\rho H$ in \eqref{eqn:2-2}, we obtain
\begin{align*}
    \partial_\tau v&=-\rho^\beta b\cdot\nabla w_\delta(X),
    &L_{d,s}v&=\rho^\beta(L_{d,s}w_\delta)(X),\\
    (\partial_\tau+L_{d,s})v&=\rho^\beta g_\delta(X)=:G_\delta(\tau,Y).
\end{align*}

By \eqref{eqn:2-2}, the operator in~\cite[Eq.~(1.2)]{FRROparabolic}
with constant angular density $C_{d,s}/2$ is $-L_{d,s}$. In polar
coordinates, with $\dd\nu_s(\theta)=(C_{d,s}/4)\dd\theta$, we have
\begin{align*}
    -L_{d,s}v(X)&=\int_{\mathbb S^{d-1}}\int_{\R}
    \frac{\Delta_{r\theta}^2v(X)}{|r|^{1+2s}}\dd r\dd\nu_s(\theta),\\
    \int_{\mathbb S^{d-1}} |e\cdot\theta|^{2s}\dd\nu_s(\theta)
    &=\frac{C_{d,s}}4\int_{\mathbb S^{d-1}}|e_1\cdot\theta|^{2s}\dd\theta>0
    \qquad (|e|=1).
\end{align*}
The factor $1/4$ follows from the evenness in $r$ and the factor
$1/2$ in \eqref{eqn:2-2}. Since $\nu_s$ is finite, the ellipticity
bounds hold uniformly in $e$.

Let $\chi\in C_c^\infty(B_3)$ be equal to one on $B_2$ with
$0\leq\chi\leq1$. Since $\chi v$ is smooth with compact spatial
support, it is a weak solution of the following equation on
$(-1,0)\times B_1$.
\begin{align*}
    (\partial_\tau+L_{d,s})(\chi v)&=G_\delta+E_\delta,\\
    E_\delta(\tau,Y)&=C_{d,s}\int_{|H|\geq2}
    \frac{(1-\chi(H))v(\tau,H)}{|Y-H|^{d+\beta}}\dd H .
\end{align*}
For $|H|\geq2$ and $|Y|<1$, we have $|Y-H|\geq |H|/2$. Hence
\begin{align*}
    |D_Y^j E_\delta(\tau,Y)|
    \leq C\|w\|_\infty\int_2^\infty t^{-1-\beta-j}\dd t
    \leq C\|w\|_\infty\qquad (j=0,1,2).
\end{align*}

Let $\mu=0$ or $0<\mu<2$ with $\mu$ and $\mu+\beta$ nonintegral.
We use $C^0$ for $L^\infty$ in the following estimates. If $w,g$
belong to $C^\mu(B_{2r}(X_0))$, let's define
\begin{align*}
    N_\mu=\|w\|_\infty+\|w\|_{C^\mu(B_{2r}(X_0))}
    +\|g\|_{C^\mu(B_{2r}(X_0))}.
\end{align*}
For $\mu>0$ and $k=\lfloor\mu\rfloor$, the convolution at $X$ uses
only values in $B_{2r}(X_0)$. In particular,
\begin{align*}
    [D_Y^kv(\tau,\cdot)]_{\mu-k,B_3}
    &\leq\rho^\mu[D^kw]_{\mu-k,B_{2r}(X_0)},\\
    [D_Y^kG_\delta(\tau,\cdot)]_{\mu-k,B_3}
    &\leq\rho^{\beta+\mu}[D^kg]_{\mu-k,B_{2r}(X_0)}.
\end{align*}
The supremum norms of derivatives of order $j\leq k$ have factors
$\rho^j$ and $\rho^{\beta+j}$, respectively. Since $\chi$ vanishes
near $\partial B_3$, by the product rule and the bounds for $E_\delta$,
for all the above values of $\mu$ we have
\begin{align*}
    \sup_{-1<\tau<0}\bigl(
    \|\chi v(\tau,\cdot)\|_{C^\mu(\R^d)}
    +\|(G_\delta+E_\delta)(\tau,\cdot)\|_{C^\mu(B_1)}\bigr)
    \leq C N_\mu .
\end{align*}

For $\mu=0$, we apply~\cite[Theorem~1.3]{FRROparabolic}.
For $0<\mu<1$, we use the spatial estimate in the proof of
\cite[Corollary~3.4]{FRROparabolic}, just before the authors take
differences in time. It requires the spatial $C^\mu$ norm of
$\chi v$ on $\R^d$ and that of $G_\delta+E_\delta$ on $B_1$,
uniformly in $\tau$. For $1<\mu<2$, we apply
\cite[Corollary~3.8, (3.42)]{FRROparabolic} with $k=1$ and
$\alpha=\mu-1$. The angular density is constant and
$\beta+\alpha$ is nonintegral in this case.

In each case, for any nonintegral $0<\theta<\mu+\beta$, we choose
$\eps>0$ so small that $\mu+\beta-\eps>\theta$ is nonintegral.
The cited estimates bound the spatial $C^\theta$ norm of $v$ on
$B_{1/2}$ by $CN_\mu$ for $\tau$ sufficiently close to zero.
Since $v$ is smooth up to $\tau=0$ and $v(0,Y)=w_\delta(X_0+\rho Y)$,
we obtain
\begin{align}\label{eqn:A-1}
    \|w_\delta\|_{C^\theta(B_{\rho/2}(X_0))}
    \leq C\rho^{-\theta}N_\mu .
\end{align}
The bound is independent of $\delta$. By compactness on smaller
balls and $w_\delta\to w$ in $L^1_{\rm loc}$, a subsequence converges
locally in $C^{\lfloor\theta\rfloor}$ to a representative of $w$.
Passing to the limit in the H\"older quotients, we obtain
\eqref{eqn:A-1} for $w$.

We apply this estimate to $g=-f(w)$. On intersecting balls the continuous
representatives agree, since they agree almost everywhere.
For $0<\alpha<1$, by the
mean value theorem, we have $[f(w)]_\alpha\leq\|f'\|_\infty[w]_\alpha$.
If $w\in C^{1,\alpha}$, then by the chain rule,
\begin{align*}
    \nabla f(w(X))-\nabla f(w(Y))
    &=f'(w(X))(\nabla w(X)-\nabla w(Y))\\
    &\quad +(f'(w(X))-f'(w(Y)))\nabla w(Y).
\end{align*}
Dividing both sides by $|X-Y|^\alpha$ and taking the supremum over
$X\ne Y$, we obtain
\begin{align*}
    [\nabla f(w)]_\alpha\leq
    \|f'\|_\infty[\nabla w]_\alpha+
    \|f''\|_\infty[w]_\alpha\|\nabla w\|_\infty .
\end{align*}
Hence, for any nonintegral $0<\mu<2$, if $w\in C^\mu$ on a ball in
$D$, then $g\in C^\mu$ on the same ball.

Since $\eta<\beta$, we can choose finitely many exponents with
\begin{align*}
    0<\mu_0<\min(\beta,1),\qquad
    0<\mu_{j+1}-\mu_j<s,\qquad
    \max(1,2+\eta-\beta)<\mu_N<2,
\end{align*}
avoiding integer values of $\mu_j$ and $\mu_j+\beta$.
Since $w,g$ are bounded, we start with $\mu=0$ and $\theta=\mu_0$
in \eqref{eqn:A-1}. At each step we replace $r$ by $\rho/4$, so the
new ball of radius $2r$ is the preceding ball of radius $\rho/2$.
By the composition estimates and \eqref{eqn:A-1}, we have
\begin{align*}
    w\in C^{\mu_j}
    \ \Longrightarrow\ (w,g)\in C^{\mu_j}
    \ \Longrightarrow\ w\in C^{\mu_{j+1}} .
\end{align*}
Since $2+\eta<\mu_N+\beta$, taking $\mu=\mu_N$ and
$\theta=2+\eta$ in \eqref{eqn:A-1} yields $w\in C^{2,\eta}$.

For $X_0\in K$ we choose $r=\min(1,\dist(K,D^c)/4)$, so that
the radii of all the smaller balls are independent of $X_0$. If
$D=\R^d$, we can take $r=1$. Let $r_*$ denote the radius of the
smallest ball. If $X,Y\in K$ and $|X-Y|<r_*$, we use the estimate
on $B_{r_*}(X)$. If $|X-Y|\geq r_*$, then
\begin{align*}
    \frac{|D^2w(X)-D^2w(Y)|}{|X-Y|^\eta}
    \leq 2r_*^{-\eta}\|D^2w\|_\infty
\end{align*}
where we take the supremum over the region in question. This proves
the desired $C^{2,\eta}$ estimate.

It remains to show that the equation holds pointwise and that we
can pass to the limit in the equation. Fix $B_{2r}(X_0)\Subset D$.
By the bound for $D^2w$ and the dominated convergence theorem, the
integral over $|H|<r$ in \eqref{eqn:2-2} is continuous on $B_r(X_0)$.
Let $J_r(X)$ denote the integral over $|H|\geq r$, including the
factor $-C_{d,s}/2$ in \eqref{eqn:2-2}. The kernel $k_r$ is defined
by $k_r(H)=C_{d,s}\mathbf1_{\{|H|\geq r\}}|H|^{-d-\beta}$.
Since $k_r$ is even and belongs to $L^1(\R^d)$, we have
\begin{align*}
    J_r(X)&=\|k_r\|_1 w(X)-(k_r*w)(X),\\
    \|(k_r*w)(\cdot+h)-k_r*w\|_\infty
    &\leq\|k_r(\cdot+h)-k_r\|_1\|w\|_\infty\to0 .
\end{align*}
It follows that $J_r$ is continuous on $B_r(X_0)$. By the local
argument following \eqref{eqn:2-2}, the sum of these two integrals
represents $L_{d,s}w$ in $D$. Hence every term in the distributional
equation is continuous and the equation holds pointwise in $D$.

For every positive integer $m$, we have $\overline B_{m+1}\subset D_j$
for all sufficiently large $j$. Hence the $C^{2,\eta}$ norms of these
$w_j$ on $\overline B_m$ are uniformly bounded. Starting with any
subsequence, by the Arzelà--Ascoli theorem and a diagonal argument
we obtain a further subsequence, still denoted by $w_j$, such that
$w_j\to w$ in $C^2$ on every $\overline B_m$ and $|w|\leq M$. 
For any $\psi\in C_c^\infty(\R^d)$, the support of $\psi$ lies in
$D_j$ for all large $j$. By the estimate following \eqref{eqn:2-2},
\begin{align*}
    |w_j(L_{d,s}\psi+b\cdot\nabla\psi)+f(w_j)\psi|
    &\leq M(|L_{d,s}\psi|+|b|\,|\nabla\psi|)
    +\max_{[-M,M]}|f|\,|\psi|\in L^1(\R^d).
\end{align*}
Hence by dominated convergence we obtain
\begin{align*}
    0&=\lim_{j\to\infty}\int_{\R^d}
       [w_j(L_{d,s}\psi+b\cdot\nabla\psi)+f(w_j)\psi]\dd X\\
     &=\int_{\R^d}[w(L_{d,s}\psi+b\cdot\nabla\psi)+f(w)\psi]\dd X .
\end{align*}
The preceding continuity argument shows that $w$ solves the equation
at every point of $\R^d$.
\end{proof}

\section*{Acknowledgments} 
C. Gui and M. Zhao were supported by the National Natural Science Foundation of China (Grant No. 12531010). C. Gui was also supported by University of Macau research grants CPG2024-00016-FST, CPG202500032-FST, CPSRG20263-0002711-FST, MYRG-GRG2023- 00139-FST-UMDF, UMDF Professorial Fellowship of Mathematics, Macao SAR FDCT0003/2023/RIA1 and Macao SAR FDCT0024/2023/RIB1. M. Zhao was also supported by the Sichuan Province Science and Technology Program (Grant No. 2025ZYD0157).

\begin{samepage}
	\noindent\textbf{Declaration of AI usage}
	The authors used ChatGPT 5.6 to help explore the proof in August 2026. The authors independently verified theorem statements and proofs and take full responsibility
	for the contents of the paper. The first version was posted on GitHub (https://mingfeng87.github.io)
	in October 2026.
	\par
\end{samepage}

\renewcommand{\baselinestretch}{1.14}

\end{document}